\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The Optimal Competitive Ratio for Randomized Online Matching on the Line},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Online algorithms and competitive analysis}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb{E}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\ALG}{\operatorname{ALG}}
\newcommand{\cost}{\operatorname{cost}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{The Optimal Competitive Ratio for\\Randomized Online Matching on the Line}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 29, 2026}

\begin{document}
\maketitle

\begin{abstract}
For irrevocable online matching to $n\ge2$ known labeled servers on the line, we give a polynomial-time randomized algorithm with optimal worst-case competitive ratio $\Theta(\sqrt{\log n})$ against an oblivious adversary. This improves the $O(\log n)$ bound of Gupta and Lewi and matches the lower bound of Peserico and Scquizzato up to constants.

For each placement on $a\ge2$ distinct sites the optimal ratio is $\Theta(\sqrt{1+H})$, where $H$ is the maximum base-two entropy of the relative gap lengths over intervals with distinct server endpoints. For any prescribed positive integer capacities, the worst placement gives $\Theta(\sqrt{\log a})$.

We lift the dual price supermartingale to a dominating martingale with unchanged initial values. Counting scales from each gap's own length bounds the length-weighted mean squared slope by $O(1+H)$, and decreasing interpolation weights as slopes approach their limits yields the sharp spatial Lipschitz loss $\Theta(\sqrt{1+H})$. For the lower bound we exchange masses of sibling intervals, keeping the mean signed imbalance at every cut in $[-1,1]$.

Since the lift is affine in the price at each state, prices at server sites suffice to mix responses. The expected guarantee holds on every fixed prefix without additive loss. The algorithm needs no advice or lookahead, uses $O(\log n)$ fair bits in total and has polynomial bit complexity for rational inputs.
\end{abstract}

\section{Introduction}

Two servers sit at $0$ and $2$, and the first request arrives at $1$.
Either match costs one, but a deterministic tie rule tells the
adversary in advance which server to request next. Requesting the
server just used brings the total cost to three, while an offline
matching costs one. A fair coin reduces the expected total to two
for either fixed continuation at $0$ or $2$. An adversary who sees
the first match can still force three.

For a sequence fixed in advance, how close can a randomized policy
come to the offline cost? With many servers, even a cheap match can
leave a neighboring interval one server short. Peserico and
Scquizzato~\cite{PS} exploited this effect at several scales. They
placed $n=2^k-1$ servers at the interior integers of $[0,N]$, where
$N=2^k$. In round $j$, one request is drawn uniformly at random in each
dyadic interval of length $2^j$ (discretized to the grid). Each round
forces travel of order $N$, while at a fixed cut only one draw per round
can contribute to the variance of the imbalance. Over $k$ rounds the
expected online cost is $\Omega(kN)$, yet the expected offline cost is
only $O(N\sqrt{k})$.
We prove that a factor of order $\sqrt{\log n}$ suffices, closing
the gap to the logarithmic upper bound of Gupta and Lewi~\cite{GL}.
For a given placement, the lengths of the gaps between servers
determine how many scales matter.

\subsection{The model and the role of the gaps}

The algorithm knows the server coordinates $S=(s_1,\ldots,s_n)$,
with separate labels for servers at the same site. On seeing $r_t$
it must irrevocably assign an unused label $i_t$, without advice or
lookahead. For a full input $r=(r_1,\ldots,r_n)$ of real requests
the two costs are
\[
 \ALG(S,r)=\sum_{t=1}^n\abs{r_t-s_{i_t}},\qquad
 \OPT(S,r)=\min_{\pi\in\mathfrak S_n}\sum_{t=1}^n\abs{r_t-s_{\pi(t)}}.
\]
On a shorter prefix the minimum ranges over injections into the labels.
The policy need not know when the input will stop.

For fixed $S$, let $\rho(S)$ be the infimum of the constants $c$ for
which a randomized online policy satisfies
$\E\ALG(S,r)\le c\,\OPT(S,r)$ on every full input fixed independently
of its random bits. The inequality allows no additive term, even when
$\OPT=0$. Prescribing the positive multiplicities $\mathbf c=(c_1,\ldots,c_a)$
in order from left to right gives the online transportation problem
on the line. We write $\rho(\mathbf c)$ for the supremum of $\rho(S)$
over those placements and $\rho_n$ for the supremum over all lists
of $n$ labels. The upper bounds will hold on every fixed prefix.

Equal spacing and successive powers of two illustrate the difference
between counting sites and measuring gaps. For $a$ equally spaced
sites the $a-1$ gaps contribute equally to the diameter. For powers
of two the largest gap alone accounts for more than half of it, and
the same pattern recurs in every subinterval with server endpoints.
The entropy of the gap proportions is $\log_2(a-1)$ in the first case
and less than two bits in the second.

The entropy of the entire list can be misleading. With one server
at each of $0,1,2,3,4,1024$, the gap proportions have entropy below
$0.05$ bits, yet the four gaps in $[0,4]$ have entropy two. A first
request at $1024$ forces a finite-ratio policy to use that server
almost surely, since the input could still have zero optimum. The
whole difficulty of the cluster remains.

For a finite ordered set $X$ we call the gaps between consecutive
sites \emph{elementary edges}. If $I$ has endpoints in $X$ and length
$L>0$, its edge proportions are $p_e=\abs e/L$ for $e\subset I$.
The \emph{gap entropy} is
\begin{equation}\label{eq:entropy}
      \mathcal H(X)=\max_I\sum_{e\subset I}p_e\log_2(1/p_e).
\end{equation}
For a singleton we take $\mathcal H(X)=0$, and for a list $S$ we
compute $\mathcal H(S)$ on its distinct sites. Logarithms without a
base are natural.

\begin{theorem}\label{thm:main}
For any positive integer capacities at $a\ge2$ sites with a total of
$n$ labels, the optimal randomized competitive ratios satisfy
\[
 \rho(S)=\Theta\!\left(\sqrt{1+\mathcal H(S)}\right),\qquad
 \rho(\mathbf c)=\Theta(\sqrt{\log a}),\qquad
 \rho_n=\Theta(\sqrt{\log n}).
\]
The first estimate holds for every placement, and all implicit
constants are absolute. The explicit two-sided bounds are those in
Section~\ref{sec:explicit}. A single randomized policy, chosen before
the first request, attains all the upper bounds in expectation on
every fixed prefix. It uses at most
$4\ceil{\log_2 n}+53$ independent fair bits in total, with no advice,
lookahead, reassignment or additive constant. Including
initialization and private replays of earlier requests, its worst-case
work per arrival is $O((a^4+n^2)\log(2n))$ exact arithmetic operations
and comparisons, including integer division for dyadic rounding.
For rational coordinates the bit complexity is polynomial in $n$ and
the input bit length.
\end{theorem}

The input lists all $n=\sum_i c_i$ labels explicitly, so the time
bound need not be polynomial in the length of a binary encoding of
the capacities alone. A rational arithmetic operation counts as one
step. On input reals we use addition, subtraction, scaling by rationals
and comparison, with truncations confined to internal rational data.
The bounds require no minimum separation, and when all servers
coincide every policy is optimal.

\subsection{Earlier bounds}

Gupta and Lewi~\cite[Theorems~1 and~2]{GL} obtained a randomized
$O(\log n)$ bound on the line by controlling the spread of the servers
and analyzing choices between neighbors. Their second algorithm gives
the same order in doubling metrics. The $\Omega(\sqrt{\log n})$ lower
bound of Peserico and Scquizzato~\cite{PS} for $n=2^k-1$ applies to
every randomized algorithm on the line. We return to their construction
for the explicit lower bound at equal spacing. On irregular sites the
intervals at a given scale need no longer tile the line.

The recursive construction of Antoniadis, Fischer and
T\"onnis~\cite{AFT} gives a logarithmic lower bound for certain local rules,
including Harmonic with fresh randomness at each request. Their
argument uses a weighted condition on the spacings and a joint event
in two sibling subtrees. Both surviving servers must lie in the
outer halves of their subtrees, away from the separating request.
For Harmonic the two subtrees evolve independently, so symmetry
gives this event probability $1/4$. Symmetric marginals alone would
allow a shared fair bit to put both survivors in their respective
left halves or both in their right halves, ruling out the event.
Our affine rule can couple decisions far apart on the line. It tests
prices against the remaining supply and the demand so far across a
whole group of sites, which can extend well beyond the two neighbors
of the request.

For the deterministic algorithm Robust Matching,
Raghvendra~\cite{RM} established the sharp order $\Theta(\log n)$ on
the line. In general metrics, Kalyanasundaram and Pruhs~\cite{KP} and,
independently, Khuller, Mitchell and Vazirani~\cite{KMV}
obtained the deterministic guarantee $2n-1$. The dependence on $n$
in the Permutation rule can persist even with four distinct sites on
the line~\cite[Theorem~1]{NPS}. For arbitrary capacities Arndt, Moseley,
Pruhs and Uetz~\cite[Theorem~1]{AMPU} obtain $2a-1$ for the deterministic
work function algorithm, with a matching lower bound over metrics.
They also use zero-cost requests to reduce prescribed capacities to
unit capacities.

For randomized matching in general metrics, Bansal, Buchbinder, Gupta
and Naor~\cite{BBGN} obtained $O(\log^2 n)$, and
Harada~\cite[Theorem~1.1]{Harada} gives $O((\log a/\log\log a)^2)$
for $a$ distinct sites. Gor, Roy and Varadarajan~\cite[Theorem~1]{GRV}
give $O(\log\Delta\log\log\Delta)$ on $\Delta$-ary
$2$-hierarchically separated trees with several servers allowed at a
leaf. Their bounded-degree embedding argument gives $O(\log a)$ on
the line. Indeed, moving each request to a nearest site costs at most
$\OPT$ in total and raises the optimum to at most $2\OPT$. The tree
bound is then constant, but the expected stretch is $O(\log a)$.
We work directly with price differences in the order of the sites.
Concurrently, Gor and Roy~\cite[Theorem~1]{GR26} obtained the same optimal
randomized order on the line through a modification of the Permutation
algorithm and a geometric variational inequality. Our approach uses
martingale lifting and also characterizes the competitive ratio for each
fixed server configuration. The four recent preprints~\cite{AMPU,Harada,GRV,GR26}
are used only for comparison.

\subsection{Why prices lead to entropy}

For the moment suppose the requests lie on a finite grid and have an
arbitrary joint law. The dual of the fractional online matching problem
gives a price $f_t(x)$ at each site $x$ after $t$ observations. This
price can fall in conditional expectation. We would like to compare
the price at arrival with the price at the end, when we can pair all
requests with their offline partners. A dominating martingale $g$
with $g_0=f_0$ allows exactly that comparison, since
$\E g_t(r_t)=\E g_n(r_t)$. The loss is the spatial Lipschitz constant
of $g_n$.

The pointwise Doob decomposition suggests adding back the predictable
decrease at each site. The resulting martingale has increments
$f_{t+1}(x)-\E_t f_{t+1}(x)$, where $\E_t$ conditions on the history
through time $t$. On two sites a unit apart, suppose the price
starts at $(0,0)$. At each visit to $(0,0)$ it either stays there
or moves permanently to $(0,-1)$, with equal probabilities. The
prices are $1$-Lipschitz supermartingales. On every step that leaves
the price at $(0,0)$, the second coordinate has raw increment zero
but centered increment $1/2$. After $t$ such steps the compensated
values differ by $t/2$.

We therefore let nearby sites share centered increments. Initially
all sites are active. Before the next observation we lower the current
prices to the conditional means of the next prices while holding the
lifted values fixed. We monitor the slacks $g-f$ at consecutive active
sites. When their difference reaches a prescribed multiple of the
distance between them, the site with greater slack leaves the active
set. At the observation each survivor takes its own centered increment.
A removed site takes a weighted average of the centered increments
at its active neighbors.

Even the choice of weights matters. At site $1$ between $0$ and
$b\ge2$, ordinary linear interpolation gives weight $1/b$ to $b$.
Each doubling of $b$ costs one unit of transport between successive
weight distributions, although the nearer endpoint stays one unit away.

We confine the interpolation density to the middle of the gap and
reuse it while the gap stays at the same scale. To protect slopes
$\sigma$ close to the allowed magnitude $M$, we weight the density
by $1-\sigma^2/M^2$ before rounding. A logarithmic energy cancels
this factor in its first variation. The signed slopes, weighted by
length, then sum to an endpoint difference, bounding the energy
increase per unit length at each scale.

An elementary gap of length $d$ in a block of length $L$ begins to
contribute at its own scale, so its total charge is
$O(d(1+\log(L/d)))$. Summing over gaps and dividing by $L$ gives
the entropy sum in \eqref{eq:entropy}, up to an additive constant
and a change of base. Since the energy dominates half the squared
slope, the length-weighted mean of $\sigma^2$ is $O(1+\mathcal H)$.
Taking $M$ to be a sufficiently large multiple of $\sqrt{1+\mathcal H}$
therefore leaves enough interpolation mass for the next scale.

\subsection{Price tests and hard inputs}

A policy obtained from the distributional argument could still require
a separate constraint at each of the $p^q$ leaves of a length-$q$
request tree on $p$ sites. We can work at the observed prefix instead.
At each trial price we find a removal and a successor state that satisfy
the required prefix inequality at that price. Once chosen, their payoff
is affine in the test price. A cutting-plane certificate combines these
pointwise guarantees into one fractional decision valid throughout the
price domain, up to a controlled rounding error.

Sampling a single state from the mixture could destroy the guarantee
at the next price. Instead we retain at most $p+1$ states and their
weights, together with the projected demand and remaining pool.
For a request between sites, interpolating prices costs at most
twice the distance to the closer site, paid outside the martingale
loss. Thus even a sequence of entirely new request locations needs
only one price variable per supply site.

For the lower bound we split an interval at server sites and draw one
independent request per split. At a cut let $Z$ be demand minus supply
to its left. Uniform sampling in each parent followed by rounding to
the left can give $\E Z>1$. Exchanging the children's shares of the
parent mass makes successive generations cancel, leaving
$\abs{\E Z}\le1$. To bound the offline cost we also need the variance
of $Z$. Enough intervals split reasonably evenly that online travel
still accumulates across scales.

The algorithm and the lower bound meet in the price comparison of
Section~\ref{sec:dual}. We derive the price tests in
Section~\ref{sec:oracle} before constructing the lift in
Section~\ref{sec:affine}, so that the properties needed for a
computable decision are clear. Sections~\ref{sec:budget}--\ref{sec:bounds}
turn fractional decisions into irrevocable assignments, with the
full policy in Section~\ref{sec:policy}. The hard input laws of
Section~\ref{sec:lower} give lower bounds for both matching and
lifting. Section~\ref{sec:work} analyzes the running time.

\section{Prices and martingales}\label{sec:dual}

Under a fixed joint law of the requests, the dual variables of
fractional online matching have a probabilistic interpretation.
They give a price process whose lift controls the expected cost
for that law. Only when we pass to a single policy for all inputs
will we need minimax.

Throughout this section $X$ is a finite subset of the line with at
least two points. We work on finite probability trees with a single
root, omit branches of probability zero and condition on the observed
tree filtration. For the explicit grid estimate we use the constants
\begin{equation}\label{eq:rates}
 M_j=256\max\{12288,64\ceil{\sqrt{1+j}}\}\qquad(j\ge0).
\end{equation}

\begin{samepage}
\begin{theorem}[Spatial martingale lifting]\label{lem:lift}
Suppose that $f_t(x)$ is adapted, is a supermartingale in $t$ at each
$x\in X$, and is $1$-Lipschitz in $x$ at every node. There is an adapted
process $g_t(x)$ which is a martingale at each $x$, satisfies $g_0=f_0$
and $g_t\ge f_t$, and is $M$-Lipschitz in space at every node. The
infimum of constants valid on all such trees, independently of the horizon,
is $\Theta(\sqrt{1+\mathcal H(X)})$, with lower bound
$\max\{1,\sqrt{\mathcal H(X)}/34\}$.
On the grid $\{0,\ldots,m\}$ the choice $M=M_{\ceil{\log_2 m}}$
suffices. For $m\ge6$ the grid also requires
$M\ge\sqrt{6(\floor{\log_2(1+m/2)}+2)}/8$.
\end{theorem}
\end{samepage}

The upper bound follows by giving all children of a node the same
affine map before the next observation. We construct that map in
Section~\ref{sec:affine}. For the matching application, suppose $n$
labeled servers lie in $X$. A fractional policy may divide each
unit request among them, subject to capacity one per label on every
history.

\subsection{Prices for a fixed law}

Under any law on $X^n$, a fractional online policy makes the same
decision on all inputs with a common observed prefix. Thus one row
of variables $x_{vi}$ suffices at each nonroot node $v$ of the tree
of positive-probability prefixes. Let $\pi_v$ be the probability of
reaching $v$, let $r_v$ be the request there and write $v\preceq\omega$
if $v$ lies on the path to leaf $\omega$. Omitting the root from all
node sums gives the program
\[
\begin{aligned}
 \text{minimize}\quad &\sum_v\pi_v\sum_i \abs{r_v-s_i}\,x_{vi}\\
 \text{subject to}\quad
   &\sum_i x_{vi}=1 &&\text{for each }v,\\
   &\sum_{v\preceq\omega}x_{vi}=1 &&\text{for each }\omega,i,\\
   &x_{vi}\ge0 &&\text{for each }v,i .
\end{aligned}
\]
Every path uses all $n$ units of supply, which explains the equalities
for each label. Conversely, nonnegativity and these equalities enforce
the capacities on every prefix, since each prefix extends to a leaf.
The feasible set is compact and contains any fixed ordering of the labels.

With free multipliers $\pi_v\alpha_v$ for rows and
$-\pi_\omega\beta_{\omega i}$ for paths, the constraint for $x_{vi}$ is
\[
 \pi_v\alpha_v-\sum_{\omega\succeq v}\pi_\omega\beta_{\omega i}
                  \le \pi_v\abs{r_v-s_i}.
\]
After division by $\pi_v$ the sum over leaves becomes a conditional
expectation. With $\E_t$ denoting conditioning on the first $t$ requests
and $\beta_i(\omega)=\beta_{\omega i}$, the dual maximizes
\[
 \E\left[\sum_{t=1}^n\alpha_t-\sum_{i=1}^n\beta_i\right]
 \quad\text{subject to}\quad
       \alpha_t\le \abs{r_t-s_i}+\E_t\beta_i\quad\text{for all }i,t .
\]
For any feasible dual solution, the largest permissible request price
at a given site is described by the envelope
\[
 f_t(x)=\min_i\bigl(\abs{x-s_i}+\E_t\beta_i\bigr),\qquad 0\le t\le n .
\]
The envelope is $1$-Lipschitz in $x$ and is a supermartingale at
each $x$, since taking the minimum before the conditional expectation
can only decrease the result. In particular $\alpha_t\le f_t(r_t)$
and $f_0(s_i)\le\E\beta_i$.

Theorem~\ref{lem:lift} lets us price all requests and servers at
the terminal time. A request location $r_t$ is already known at
time $t$, so we may condition separately on its possible values.
The martingale identities for requests and servers are therefore
\[
       \E g_t(r_t)=\E g_n(r_t),\qquad
       \E g_n(s_i)=g_0(s_i)=f_0(s_i).
\]
Domination at arrival and equality at the root now give
\[
\begin{aligned}
 \E\left[\sum_t\alpha_t-\sum_i\beta_i\right]
 &\le \E\left[\sum_t g_t(r_t)-\sum_i g_0(s_i)\right]\\
 &= \E\left[\sum_t g_n(r_t)-\sum_i g_n(s_i)\right]
 \le M\,\E\OPT .
\end{aligned}
\]
The last inequality pairs terminal prices along an optimal matching
at each leaf. Finite linear programming duality therefore bounds the
minimum expected fractional cost by $M\,\E\OPT$.

\subsection{One policy for all inputs}

A policy on a support tree extends to the full tree by spending any
remaining capacity on the other branches. Hence for every probability
vector $p$ on the leaves we have a bound on the minimum over the
same compact polytope $\mathcal X$ of full-tree policies. If
$c_\omega(x)$ denotes the cost of $x$ at leaf $\omega$, finite matrix
minimax applied to the vertices of $\mathcal X$ and the leaves gives
\[
 \min_{x\in\mathcal X}\max_\omega
      \bigl(c_\omega(x)-M\OPT_\omega\bigr)
 =\max_p\min_{x\in\mathcal X}
      \sum_\omega p_\omega\bigl(c_\omega(x)-M\OPT_\omega\bigr)
 \le0 .
\]
Averaging vertex policies gives a point of $\mathcal X$ by convexity.
Working with differences makes the conclusion valid even on leaves
of zero optimum.

On the unit grid with the stated integer $M$, the leaf inequalities
$c_\omega(x)\le M\OPT_\omega$ have integer data. Successive linear
minimizations can select the lexicographically least feasible point
using only the grid, horizon and server list. This finite rational
construction explains existence, but the tree can have exponentially
many leaves. We next replace both programs by price tests at a single
observed prefix.

\section{From affine prices to online decisions}\label{sec:oracle}

The terminal comparison paired each request price with the price of
its offline partner. At an intermediate time we still have unused
supply, and different continuations may make different parts of it
valuable. To avoid guessing the continuation we account for the
remaining supply at every admissible price at once.

The invariant is simplest for exact decisions starting at time zero
with all requests at supply sites. We regard the initial supply $S$
as a mass on these sites. After $t$ requests let $A$ be the remaining
mass, $C$ the service cost and
$\mu=\sum_{j\le t}\delta_{r_j}-S$. A price $f$ is a $1$-Lipschitz
function on the sites, and $\langle\xi,f\rangle$ denotes integration
against a signed mass $\xi$. We seek a convex combination of affine
maps $g_L$ whose average, denoted by $\E_L$, satisfies
\[
     \langle A,f\rangle+\E_L\langle\mu,g_L(f)\rangle\ge C
                       \qquad\text{for every price }f .
\]
The two terms cancel at the start, when $A=S$, $\mu=-S$ and the
map is the identity. Once $A$ is empty, pairing the terms in $\mu$
along an offline matching bounds $C$ by its cost times the common
Lipschitz bound. In between, affinity will let us preserve the entire
family of inequalities with a single fractional removal per request.

\subsection{Affine maps on the supply sites}

A local problem has $p=d+1$ sites
$X=\{x_0<\cdots<x_d\}\subseteq[0,m]\cap\mathbb Z$ and nonnegative
integer supply of total $1\le q\le n$ on $X$. For each such group
we allow an error of $1/n$ per arrival, using the common grid bound
$m$ and mass denominator $Q$ given by
\[
   m=2^{24}n^2,\qquad Q=2^{\ceil{\log_2(64n^2m)}} .
\]
The spatial bound depends on the local gaps. To compute it by
rational comparisons we count levels between an edge length
and the length of its enclosing interval. With
$\ell_{\rm sc}(t)=\floor{\log_{33/32}t}$ for $t>0$ and the proportions
from \eqref{eq:entropy}, let
\[
 D(X)=\max_I\sum_{e\subset I}p_e\bigl(\ell_{\rm sc}(L)-\ell_{\rm sc}(\abs e)\bigr),
 \qquad j(X)=\floor{D(X)/23}.
\]
For a singleton $D(X)=0$. Otherwise $(33/32)^{23}>2$ gives
$\ell_{\rm sc}(L)-\ell_{\rm sc}(\abs e)\le1+23\log_2(L/\abs e)$.
Averaging with weights $p_e$ and using
$\mathcal H(X)\le\log_2(p-1)$ for $p\ge2$ yields
\begin{equation}\label{eq:levelcount}
 D(X)\le 1+23\mathcal H(X),\qquad
 j(X)\le\ceil{\log_2 p}.
\end{equation}
The algorithm uses $M=M_{j(X)}$ from \eqref{eq:rates} and the denominator
$J=2^{\ceil{\log_2(4096mM)}}$ for the interpolation weights. Comparing
integer lengths with powers of $33/32$ suffices to compute $D(X)$
without evaluating any entropy.

We need a map that can be tested repeatedly at different prices before
we commit to its successor. The following lemma gives such maps and a
way of changing the argument while preserving the value.

\begin{samepage}
\begin{lemma}[Affine lift]\label{lem:affine}
For any integer $m\ge1$, nonempty $X\subseteq\{0,\ldots,m\}$ and
integer $M\ge M_{j(X)}$, there is a family of states with the following properties. A state $L$ represents $g_L(f)=b_L+P_L f$, where each row of $P_L$
is a probability measure supported on at most two sites. The initial
map is the identity. For every reachable state and every price $f$,
\[
              g_L(f)\ge f,\qquad \operatorname{Lip}(g_L(f))\le M.
\]
Given prices $F\ge f$ we can construct a child $L'$ satisfying
\begin{equation}\label{eq:freeze}
                    g_{L'}(f)=g_L(F).
\end{equation}
\end{lemma}
\end{samepage}

We may copy a state before creating a child. Section~\ref{sec:affine}
proves the lemma and constructs the rows with short rational descriptions.

To see how \eqref{eq:freeze} produces a martingale, we start with
the identity at the root and set
$g_t=g_L(F)$ at a node with state $L$ and price $F=f_t$. The
conditional mean $f=\E_t f_{t+1}$ is itself a price and satisfies
$f\le F$. Thus we can choose $L'$ from $L,F,f$ \emph{before} the next
observation and give every child that same state. Subtracting the two
evaluations of this fixed affine map gives
\[
  g_{t+1}-g_t
    =g_{L'}(f_{t+1})-g_{L'}(f)
    =P_{L'}\bigl(f_{t+1}-\E_t f_{t+1}\bigr).
\]
The matrix $P_{L'}$ is known at time $t$, even though the choice of
state may depend on the prices. In particular,
\[
        \E_t g_{t+1}=g_{L'}(\E_t f_{t+1})=g_{L'}(f)=g_L(F).
\]
Lemma~\ref{lem:affine} gives domination and the spatial bound at every
node. On the full unit grid $D(X)=\ell_{\rm sc}(m)$, so
$j(X)\le\ceil{\log_2 m}$ as required in Theorem~\ref{lem:lift}.

\subsection{Requests between sites and initialization}

A new request location need not enlarge the price domain. For a grid
request $r$ between two sites, let $\eta_r$ be the linear interpolation
weights on the bracketing sites. At a site $\eta_r$ is its point mass,
and beyond the hull it is the point mass at the nearer endpoint.
The extension $\bar u(r)=\langle\eta_r,u\rangle$ preserves the Lipschitz
bound. Between sites at distances $l,b>0$ the interpolated distance to
$r$ is $2lb/(l+b)$, so everywhere
\[
 e(r)=\langle\eta_r,\abs{\cdot-r}\rangle
       \le 2\operatorname{dist}(r,X).
\]
Interpolation affects only prices, since we measure service cost
from the request itself.

Besides the interpolation error and a numerical loss of at most
$1/n$ per step, the invariant must accommodate changes of scale.
In Section~\ref{sec:budget} we may have to start a fresh computation
after $t_0$ requests. Any injection of these requests into supply,
of grid cost $D_0$, will do for this private initialization, which
leaves all earlier assignments intact. An ordinary start corresponds
to $t_0=D_0=0$.

For $t\ge t_0$ the signed mass and accumulated interpolation error are
\[
  \mu=\sum_{j\le t}\eta_{r_j}-S,\qquad
  E_t=\sum_{t_0<j\le t} e(r_j).
\]
With the injection included in $C$, the invariant becomes
\begin{equation}\label{eq:inv}
  \langle A,f\rangle+\E_L\langle\mu,g_L(f)\rangle
      \ge C-2D_0-E_t-(t-t_0)/n
                 \qquad\text{for every price }f .
\end{equation}
At initialization the identity map makes the left side the sum of
$\bar f(r_j)-f(s_{i_j})$ over the injection, which is at least
$-D_0$ by the Lipschitz bound. Since $C$ already equals $D_0$,
subtracting $2D_0$ makes the required threshold exactly $-D_0$.

At $t=q$ the empty pool contributes nothing to \eqref{eq:inv}.
Pairing each $\bar g_L(r_j)$ with the price of its offline partner
bounds the state term by
$M\OPT_{\rm grid}$, and the interpolation cost satisfies
$E_q\le2\OPT_{\rm grid}$. For a shorter prefix, any comparison
injection of cost $D$ extends at zero additional cost by appending
requests at the unused servers. Since further service costs are
nonnegative, every such prefix satisfies
\begin{equation}\label{eq:prefixcost}
                  C\le (M+2)D+2D_0+q/n .
\end{equation}
In particular, on restarting we can pay for the initial injection
without solving the earlier price problems again.

\subsection{A response to one price}

For the next request $r$ write $\mu'=\mu+\eta_r$ and let $B_t$ denote
the right side of \eqref{eq:inv}. Removing a unit $y\le A$ costs
$d_r(y)=\langle y,\abs{\cdot-r}\rangle$ in travel and reduces the
value of the remaining supply by $\langle y,f\rangle$. At a trial
price $f$ the cheapest unit for these two costs together comes from
the sites $i\in X$ in increasing order of $\abs{i-r}+f(i)$, with
ties broken by site order.

Let $z$ be the last value of $\abs{i-r}+f(i)$ used in the removal.
Raising every smaller value to $z$ converts the cost of the chosen
unit into a change in the value of the \emph{old} pool. The raised price
\[
                F(i)=\max\{f(i),z-\abs{i-r}\}
\]
is $1$-Lipschitz. All strictly cheaper sites are exhausted and ties
contribute zero to the increase, so
$\langle A,F-f\rangle=z-d_r(y)-\langle y,f\rangle$. Equivalently,
\begin{equation}\label{eq:raise}
       \langle A-y,f\rangle-d_r(y)=\langle A,F\rangle-z .
\end{equation}

Because the old invariant holds at \emph{every} price, we can now
use it at $F$. A maximizer $L$ of $\langle\mu,g_L(F)\rangle$ in the
old support scores at least the average there. Its child $L'$ from
\eqref{eq:freeze} preserves that score at $f$. Once the response
$(y,L')$ is fixed, its payoff at a test price $u$ is the affine function
\[
        V(u)=\langle A-y,u\rangle+\langle\mu',g_{L'}(u)\rangle-d_r(y).
\]
At $u=f$, the freezing identity and \eqref{eq:raise} turn this into
\[
  \langle A,F\rangle+\langle\mu,g_L(F)\rangle
       +\langle\eta_r,g_L(F)\rangle-z .
\]
By the choice of $L$ the first two terms sum to at least $B_t$.
For the new request, domination gives
$\langle\eta_r,g_L(F)\rangle\ge\langle\eta_r,F\rangle\ge z-e(r)$.
We obtain $V(f)\ge B_t-e(r)$, with no factor $M$ multiplying the
interpolation error.

For the first request at $1$ between the two servers at $0$ and $2$,
we have $\eta_1=(1/2,1/2)$ and $e(1)=1$. A trial price increasing
from left to right selects the left server, and a decreasing one
selects the right. In either case $F=f$ on the two sites, so the
lift remains the identity. At a test price $u$ with
$\delta=u(2)-u(0)\in[-2,2]$, the payoffs are
\[
          V_{\rm L}(u)=-1+\delta/2,\qquad
          V_{\rm R}(u)=-1-\delta/2 .
\]
Each falls to $-2$ at one end of the price interval, yet their
average is identically $-1$, exactly the threshold $B_0-e(1)$.
In higher dimensions we need to find such a mixture with only
polynomially many price tests, allowing a small loss.

\subsection{One removal valid at every price}

Adding a constant to $u$ leaves $V$ unchanged, since the signed mass
$A-y+\mu'P_{L'}$ has total zero. Thus we can normalize $u(x_0)=0$
and parameterize $u=f_x$ by its consecutive slopes $x\in[-1,1]^d$.
The coefficient of each slope is the corresponding edge length times
the mass strictly to its right. Positive mass is at most
$(q-t-1)+(t+1)=q$ and negative mass has magnitude at most $q$.
Consequently the gradient has $\ell_1$ norm at most $qm\le R=nm$.

The following lemma turns a guarantee at each queried point into
one guarantee on the whole cube. Its proof in Appendix~\ref{sec:cuts}
also gives the rational implementation used below.

\begin{lemma}\label{lem:cuts}
At each $x\in[-1,1]^d$ suppose an oracle returns an affine function
$V$ with $V(x)\ge B$ and gradient of $\ell_1$ norm at most $R\ge1$.
For $0<\rho\le1/2$, a convex combination of the returned functions
with value at least $B-4R\rho$ throughout the cube can be found with
$O(d^2\log(2d/\rho))$ calls for $d\ge1$. One call suffices for $d=0$.
The procedure need not know $B$.
\end{lemma}

The pool lies on the $1/Q$ mesh. Rounding each queried slope down
to this mesh keeps the response data rational. Although rounding can
change which removal or state we choose, the gradient bound applies
to the \emph{same} response evaluated at two points. The response
found at the rounded price therefore has value at least
$B_t-e(r)-R/Q$ at the original $x$. With $\rho=1/(64nR)$,
Lemma~\ref{lem:cuts} gives a mixture with payoff at least
$B_t-e(r)-R/Q-4R\rho$ everywhere.

Rounding the remaining masses site by site could change their sum.
We therefore average the \emph{cumulative} mass of $A-y$ through
site $x_i$ over the mixture, obtaining $F_i$. With $F_{-1}=0$,
successive differences of $\floor{QF_i}/Q$ give a feasible pool $A'$
because
\[
 0\le\floor{QF_i}-\floor{QF_{i-1}}\le QA(x_i),
\]
where the upper bound uses integrality of $QA(x_i)$. The last
cumulative mass is an integer and remains exact. Summation by parts
also bounds the error against any price, or against distance to $r$,
by $m/Q$, the maximum cumulative error times the total length of
the edges. Removing $A-A'$ and charging its actual cost thus incurs
a total loss of at most
\[
    R/Q+4R\rho+2m/Q\le (5+2/n)/(64n)<1/n.
\]
Thus the new prefix stays within the allowance in \eqref{eq:inv}.

The rounded pool and cost are common to all children. Even if their
active sites differ, it suffices to preserve the mean of the affine
functions $x\mapsto\langle\mu',g_{L'}(f_x)\rangle$. Restoring a
constant to the price adds the same multiple of $\mu'(X)$ to each
function.

This observation limits the memory needed for the next request.
We represent each function by a column with a leading one, its
intercept and its $d$ coefficients. As weighted columns arrive, we
keep those of positive weight linearly independent. Any dependence
introduced by one new column is unique up to scale, and its coefficients
sum to zero by the first row. Moving the weights along it until one
first vanishes preserves the mean and the total weight. Deleting the
zero entries restores independence and leaves at most $d+2=p+1$
states per group per budget.

\section{The geometry of the affine lift}\label{sec:affine}

In the two-site example of the Doob decomposition, all the predictable
decrease occurs at one site. Sharing a centered increment stops the
lifted values from moving farther apart. With many sites, the neighbors
supplying these increments can themselves disappear. We must pay for
changes of neighbors out of the accumulated slack and still control
slopes deep inside a gap.

\begin{proof}[Proof of Lemma~\ref{lem:affine}]
Every state is reached along a finite chain, so we can work
deterministically along one such chain. For a fixed state, changing
the price argument from $f$ to $u$ adds $P(u-f)$ to $g$. We call
this an \emph{innovation}. In the martingale application $f$ is the
conditional mean and $u$ the observed price, but the lemma allows
any trial price $u$. To form a child we evaluate the parent at $F$
and move linearly down to $f\le F$ while holding $g$ fixed. The
rows of $P$ may change during this \emph{drift}, so the new offset is
\[
             b_{L'}=b_L+P_L F-P_{L'} f .
\]
The offset enforces \eqref{eq:freeze}, and a final innovation tests
the resulting state at an arbitrary price.

\subsection{Active sites and their slacks}

The construction starts with $g=f=0$, all sites active and $P$ the
identity. On the active set we require the slacks $h_i=g(i)-f(i)$
to be nonnegative and $K$-Lipschitz, where
\[
       K=255,\qquad K_+=K+1=256 .
\]
An active row $P_i=\delta_i$ leaves its slack unchanged at innovations,
and the slack can only increase during a drift. To control differences
of slacks, at the first equality $\abs{h_i-h_j}=K\abs{i-j}$ between
consecutive active sites we delete the one with greater slack from
the active set. We resolve ties from left to right, checking new
neighbors after each deletion, including at the end of the drift.
Restriction preserves the Lipschitz inequality, so $g$ remains
$K_+$-Lipschitz on the active sites throughout. At most $p-1$ sites
can be deleted along a chain.

Outside the span of the active sites a row follows the nearest one.
Between consecutive active sites it distributes its unit mass over
the two endpoints. With linear interpolation at $1$ in $[0,b]$, doubling
$b\ge2$ moves mass $1/(2b)$ from $b$ to $0$ and the same amount
from $b$ to $2b$. The two moves cost one in total. To prevent such
costs from accumulating, we leave a strip at each end free of density
and keep the density fixed through small enlargements of the gap.

\subsection{An interpolation rule for a growing gap}

The width of an end strip will also determine how far a gap can
grow before we change its interpolation rule. The constants are
\[
 \tau=1/32,\qquad \lambda=1+\tau,\qquad c=29/32,\qquad
 J=2^{\ceil{\log_2(4096mM)}} .
\]
A finite gap of length $l$ has level $\ell_{\rm sc}(l)$, determined
by successive powers of $\lambda$. When two gaps merge, a constituent
at the level of the enlarged gap passes its rule to the new gap.
There can be at most one such constituent since $\lambda<2$. If
neither qualifies, the merger starts a fresh rule, as does each
initial gap. The gap $I=[a,b]$ of length $L=b-a$ at the start of a
rule is its \emph{base}. As long as the rule persists, the current
endpoints satisfy $a'\le a$, $b'\ge b$ and $b'-a'<\lambda L$.

An elementary edge $e$ of $X$ whose initial slope $\sigma_e$ under
$g$ is close to either limit $\pm M$ should receive little of the
next change in endpoint values. We therefore save the slopes on the
base when the rule starts and weight each edge by the unused fraction
of its squared slope bound. If $\theta_e$ is the fraction of $e$
in the core $[a+\tau L,b-\tau L]$, taken as zero off the base, the
weights and normalizing mass are
\[
 w_e=1-\sigma_e^2/M^2,\qquad
 \widehat w_e=J^{-1}\floor{Jw_e},\qquad
 N=\sum_{e\subset I}\abs e\,\theta_e\widehat w_e .
\]
The probability that $P_x$ gives to $b'$ is the integral from $a'$
to $x$ of the density $\theta_e\widehat w_e/N$ on each edge, with
the balance at $a'$. Added edges have zero density. At a vertex this
integral is exactly the integral of $\widehat w_e/N$ over the portion
of the core to its left, even if a core boundary cuts a long edge.

At each fresh installation we will need the bounds
\begin{equation}\label{eq:install}
 \abs{\sigma_e}<M,\qquad
 \sum_{e\subset I}\abs e(1-\widehat w_e)\le L/32,\qquad N\ge cL .
\end{equation}
The initial slopes vanish, so these bounds hold at the start. We
induct on fresh installations. Just before the next one, all rules
used so far satisfy \eqref{eq:install} at their respective starting
times. Over this history we bound slope changes and then the movement
of each row. The movement estimate yields domination and bounds the
endpoint error in the energy calculation for each earlier rule.
Summing the resulting energy increases will prove \eqref{eq:install}
on the new base before we use any of its rows.

During one rule let $G$ be the value of $g$ at the right endpoint
minus its value at the left, initially $G_0$. The endpoints themselves
may move, so we separate the sum $\Delta G_{\rm inn}$ of the
changes at innovations from changes due to replacement of endpoints.
At each replacement the old and new endpoints were active together,
so the sum of the absolute replacement changes is at most
$K_+(\lambda-1)L$. Since a drift holds $g$ fixed,
$\abs{G_0}\le K_+L$ and $\abs G\le\lambda K_+L$ imply
$\abs{\Delta G_{\rm inn}}\le2\lambda K_+L$.
Only innovations can change the slope on a given edge. Differencing
consecutive rows and summing the innovations on a base edge gives
\begin{equation}\label{eq:fixed}
 s_e=\sigma_e+\theta_e\widehat w_e u,\qquad
 u=\frac{\Delta G_{\rm inn}}{N},\qquad
 \abs u\le (66/29)K_+<2.28K_+ .
\end{equation}
On added edges the rows agree, so their slopes remain fixed. Since
$\widehat w_e\le w_e$ and $M\ge12288K_+$, the distance from the
squared slope limit satisfies
\begin{equation}\label{eq:wall}
  1-s_e^2/M^2\ge w_e(1-2\abs u/M-u^2/M^2)
                \ge (1-1/1024)w_e>0 .
\end{equation}
In particular the rounded weight on an old base edge changes by at
most
\begin{equation}\label{eq:weightchange}
                 2(2.28)K_+/M+1/J\le\varepsilon=1/2048
\end{equation}
between that installation and the next fresh base containing the edge.
Indeed, both slope magnitudes are below $M$, and if another rule is
inherited in the meantime the old edge has zero density until the next
fresh installation. These estimates use only \eqref{eq:install} for
rules already in force.

\subsection{Movement of a row}

For equal masses on the line let $W$ denote the minimum transport
cost. It equals the integral of the absolute cumulative imbalance,
since that much mass must cross each cut and increasing-order transport
attains all cut bounds together. By integrating against a coupling,
the difference of the two integrals of a Lipschitz function is at
most its Lipschitz constant times $W$ in absolute value.

For a site $x$ we must pay for every change of row and, at the end,
for comparing the last row with $\delta_x$. Even if one endpoint
travels very far, the distance to the nearer one suffices. More
precisely, if $D$ is the distance from $x$ to the active set at an
arbitrary stopping instant, we claim
\begin{equation}\label{eq:row}
  \sum_{\rm deletions} W(P_x^-,P_x^+)+W(P_x^{\rm final},\delta_x)\le16D .
\end{equation}
An active $x$ has always used $\delta_x$ and incurs no cost.
Otherwise, after reflection if necessary, a nearest final site
lies on the left. Let $l,r$ be the distances to the nearest active
sites on the two sides, both zero while $x$ is active. The distances
are nondecreasing and $l$ ends at $D$. We denote by $\pi$ the
probability on the right, initially zero. If the right side disappears
we set $\pi=0$ and freeze $r$ for this movement calculation.

At a deletion, with primes denoting new values, moving probability
between the old endpoints before moving the endpoints themselves
costs at most
\[
       (1-\pi')\Delta l+\pi'\Delta r+(l+r)\abs{\pi'-\pi}.
\]
Adding the change in $(1-\pi)l+\pi r$ includes the final return to
$\delta_x$ when we sum. The identity
$(1-\pi')\Delta l-l\Delta\pi=\Delta l-\Delta(\pi l)$ leaves a
nonpositive terminal term, so the left side of \eqref{eq:row} is at
most
\begin{equation}\label{eq:moveaff}
        2\left[D+\sum \pi'\Delta r+\sum(l+r)(\pi'-\pi)_+\right].
\end{equation}
For a finite gap with base length $L$, the amount of core to the
left of $x$ gives $\pi\le(l/L-\tau)_+/c$, also on extensions.
As $l\le D$ and $r\le\lambda L$, a right endpoint sum for a
nonincreasing function bounds the first sum by
\[
 \sum \pi'\Delta r\le
 \int_0^\infty\min\{1,(\lambda D/t-\tau)_+/c\}\,dt
 =\frac{33}{29}\log(30)D .
\]
The two breakpoints are $\lambda D/(c+\tau)$ and $\lambda D/\tau$.

The second sum in \eqref{eq:moveaff} charges only increases of
probability on the right. Within one level the fixed density keeps
$\pi$ constant after $x$ enters the interior of a finite gap.
We record the first such entry at each successive level, writing
$L_i$ for the base length, $z_i$
for the left distance \emph{at entry} and $\pi_i$ for the probability.
An ordinary entry starts a new base. At an inherited entry $x$ lies
in an extension, possibly on its boundary, so all the core mass lies
on one side of $x$. The following alternatives apply even at the
first deletion of $x$.
\[
 \begin{array}{c|cc}
   &\pi_i&\text{left distance at entry}\\ \hline
   \text{left extension}&0& z_i\le\tau L_i\\
   \text{right extension}&1& z_i\ge L_i .
 \end{array}
\]
The estimate we need for each increase $\pi_{i+1}>\pi_i$ is
\begin{equation}\label{eq:records}
 cL_i(\pi_{i+1}-\pi_i)\le z_{i+1}-z_i+\tau(L_{i+1}-L_i)+\varepsilon L_i .
\end{equation}

If the new base is inherited from the left of $x$, the entire old
gap lies in added length at most $\tau L_{i+1}$. Hence the increase
in left distance alone suffices, since
$z_{i+1}-z_i\ge(1-\tau)L_{i+1}\ge cL_i$. Inheritance from the right
sets the probability to zero. If only the old entry was
inherited, it must have been in a left extension, since a right
extension starts at probability one. The new unnormalized mass left
of $x$ is then at most
$(z_{i+1}-\tau L_{i+1})_+\le z_{i+1}-z_i$, and the new denominator
is at least $cL_{i+1}$.

For two ordinary entries the new base contains the old one. With
$A,B$ the old unnormalized core masses on the left and right of
$x$, and $A',B'$ the new masses, the change from $\pi=\pi_i$
to $\pi'=\pi_{i+1}$ satisfies
\[
 N_{\rm old}(\pi'-\pi)=(1-\pi')(A'-A)+\pi'(B-B').
\]
A positive change means that the new core starts before $x$ and the
old core ends after it. As the endpoints move outwards, the gain in
core length on the left is at most $z_{i+1}-z_i$ and the loss on the
right at most $\tau(L_{i+1}-L_i)$. On the common portions the weight
change costs at most $\varepsilon L_i$ in total by
\eqref{eq:weightchange}. Together these give \eqref{eq:records}.

The initial deletion has old length zero, and losing the right
endpoint cannot increase its probability. At the last positive
increase the new base has length $L_*\le D/\tau$, since positive
probability requires $l\ge\tau L_*$. The preceding base lengths sum
to at most $33L_*$ by summing the upper boundaries of their strictly
increasing geometric bins. The two monotone increments on the right
of \eqref{eq:records} each sum to at most $D$. As the old \emph{full}
length in \eqref{eq:moveaff} is at most $\lambda L_i$, the last sum
there is bounded by $(\lambda/c)(2+33\varepsilon/\tau)D$, also valid
when there is no increase. Substitution and $\log(30)<7/2$ give
\[
 2\bigl[1+(33/29)(7/2+2+33\cdot32/2048)\bigr]<16,
\]
as required in \eqref{eq:row}.

\subsection{Paying for movement by drift}

Each row earns slack from the active sites it follows. Let $C_x$ be
the cumulative integral of $P_x\,dh$ over the deletion-free pieces of
drift, where $dh$ is the vector of active slack increments. The
difference $g(x)-P_x f$ increases by this amount during drift, stays
fixed at innovations and loses at most the transport cost of the row
at a deletion. Comparing the final row with $\delta_x$ by
\eqref{eq:row} gives
\begin{equation}\label{eq:dom}
                        g(x)-f(x)\ge C_x-16D .
\end{equation}
Nonnegativity of $C_x$ settles the case $D=0$. For $D>0$ we need
to collect at least $16D$ from the active neighbors, each weighted
by its probability in the row. Counting only the nearer side risks missing
the increase that forced the farther site to disappear. Allowing
more distant sites captures more drift at the expense of a weaker
lower bound on their row probabilities. We will integrate these
bounds over the distance ratio.

For a threshold $3\le b\le10$ we count increases on the left when
$l\le br$ and on the right when $r\le bl$. From now on a missing
side has infinite distance and contributes no increases. While $x$
is active both sides count. Each counted side has row probability
at least
\[
                       q_b=\frac{33/(b+1)-3}{29}.
\]
Indeed, the probability on the left equals the normalized core mass
to the right of $x$. In a gap of length $L+\delta$ with
$0\le\delta\le\tau L$, the condition $l\le br$ implies
$r\ge(L+\delta)/(b+1)$. At most $\delta+\tau L$ of this distance
lies beyond the right end of the core. The tail to the right of $x$
therefore has length at least $(L+\delta)/(b+1)-\delta-\tau L$,
with the entire core available if $x$ precedes it.

If the weight loss on the core is $s$, the probability is smallest
when all that loss falls in the tail. The ratio of tail length
minus $s$ to core length minus $s$ decreases with $s$. Thus the
worst bounds allowed by \eqref{eq:install} and the growth of the
gap, namely $s=L/32$ and $\delta=\tau L$, give
\[
 \frac{(1+\tau)/(b+1)-2\tau-1/32}{1-2\tau-1/32}=q_b .
\]
Reflection handles the right side. A lone side has probability one,
and at an active site the two copies can share the unit mass since
$2q_3=21/58<1$.

To see how much drift a threshold captures, we measure progress
towards the \emph{fixed terminal} distance $D$ by
\[
 L_x^*=\min\{D,l+h_{\rm left}/K\},\qquad
 R_x^*=\min\{D,r+h_{\rm right}/K\},
\]
with value $D$ on a missing side. Both values rise from zero to $D$,
and the cap frees us from counting any further drift on a side
once it reaches $D$. The Lipschitz bound on active slacks gives
$L_x^*\le R_x^*+2l$ and $R_x^*\le L_x^*+2r$. When a neighbor moves
out by $z$, its scaled slack changes by at most $z$. The value on
that side therefore increases by an amount in $[0,2z]$.

The smaller of the two values is unchanged by deletion. Indeed, before
truncation it is the minimum of distance to $x$ plus scaled slack over
all active sites, since on each side the nearest site attains that
side's minimum. The neighbor responsible for a deletion has slack
smaller by $K$ times the distance between the pair. By the triangle
inequality it is at least as good a minimizer as the deleted site.

The minimum thus rises entirely by drift, some of which may occur
on a side too far away to count. If $T_b$ is the sum of the counted
drift increments of the two truncated values, we claim that
\begin{equation}\label{eq:Tb}
                   T_b\ge(1-2/(b-1))D.
\end{equation}
Here the loss comes from tracing the nearer side backwards from the
last missed increase. Each change of side costs at most twice the
shorter distance, and these distances decrease geometrically in
reverse time.

Splitting each deletion-free drift at the times the values reach
their caps leaves finitely many pieces. We record each increase at
the end of its piece, before any simultaneous deletion. If every
increase counts, following the minimum gives $D\le T_b$. Otherwise
we may suppose by reflection that the last uncounted positive
increase was on the left, ending at $v$. Since the left value was
below its cap during this increase, $r(v)<l(v)/b<D/b$.

After $v$ the minimum grows by at most the counted amount. At $v$
it is at most $R_x^*(v)$, so it suffices to trace the right value
backwards. We stop at the end $u$ of its last uncounted positive
increase, or at the start if there was none. The right side stays
finite on this stretch. All its drift after $u$ counts, and its jumps
cost at most twice the increase in $r$. Writing $T_b(u,v]$ for the
counted total on the stretch, we obtain
\[
 \begin{aligned}
 R_x^*(v)&\le R_x^*(u)+T_b(u,v]+2(r(v)-r(u))\\
         &\le L_x^*(u)+T_b(u,v]+2r(v).
 \end{aligned}
\]
If $u$ is the start, both values vanish there and the estimate
is complete. Otherwise the uncounted right increase at $u$ implies
$l(u)<r(u)/b\le r(v)/b$, allowing us to switch back to the left.
At successive switches the distances satisfy
\[
 r(v)<D/b,\qquad l(u)<D/b^2,\qquad r(u')<D/b^3,\quad\ldots
\]
where $u'$ is the next earlier switch if one is needed. The counted
time intervals are disjoint, and the finite backward traversal ends
at the start. Thus $D\le T_b+2D\sum_{j\ge1}b^{-j}=T_b+2D/(b-1)$,
which is \eqref{eq:Tb}.

Between deletions a side gains at most $dh/K$ from drift at its
active endpoint, so any one threshold gives $C_x/K\ge q_bT_b$.
The two factors in this estimate favor opposite ends of the range.
The probability bound vanishes at $b=10$, while the lower bound
in \eqref{eq:Tb} vanishes at $b=3$. Even the best single threshold
in this estimate falls short of $16D$. In the variable $t=1/(b+1)$
we have
\[
 q_b=\frac{33}{29}\left(t-\frac1{11}\right),\qquad
 1-\frac{2}{b-1}=\frac{1-4t}{1-2t},
 \qquad \frac1{11}\le t\le\frac14 .
\]
Since $1-2t\ge1/2$ and the product of the distances from $t$ to
the two endpoints is at most a quarter of the squared interval
length, $Kq_b(1-2/(b-1))\le (66K/29)(1/4-1/11)^2<16$.

\begin{samepage}
Each increment, however, has its own distance ratio. The values of
$t$ for which it counts form an initial interval, possibly empty.
For instance, when $l,r$ are positive and finite the left side
counts precisely when $t\le r/(l+r)$. If the interval ends at
$t_*$, its length times $33/29$ is exactly $q_{(1-t_*)/t_*}$,
at most the row probability on that side. This also covers
an active $x$, since the two copies together use
at most $2q_3$. Integrating the finite sum of counted increments
and then applying \eqref{eq:Tb} yields
\[
 \frac{C_x}{K}
 \ge \frac{33}{29}\int_{1/11}^{1/4}T_{(1-t)/t}\,dt
 \ge \frac{33D}{29}\int_{1/11}^{1/4}\frac{1-4t}{1-2t}\,dt
 \ge \frac{49}{696}D .
\]
For the last inequality, $1/(1-2t)\ge11/9$ and the integral of
$1-4t$ is $49/968$. Thus $C_x\ge(4165/232)D>16D$, which pays for
the entire row movement in \eqref{eq:dom}.
\end{samepage}

For the energy estimate we also need to compare $g(x)$ with the
lifted value at a gap endpoint. The same movement bound applies
to $g(x)-P_xg$, which starts at zero. Each innovation adds the same
amount to $g(x)$ and $P_xg$, and both stay fixed during drift
between deletions. At a deletion the old and new rows
are supported on the old active set, so the change has magnitude at
most $K_+W(P_x^-,P_x^+)$. For either current endpoint $a$, both the
final row and $\delta_a$ are supported on active sites. Hence
$\abs{P_xg-g(a)}\le K_+W(P_x,\delta_a)$. We may bound the latter
transport distance by $W(P_x,\delta_x)+\abs{x-a}$ without assuming
any slope bound at $x$ itself. Summing over deletions and using
\eqref{eq:row} with $D\le\abs{x-a}$ yields
\begin{equation}\label{eq:endpoint}
                 \abs{g(x)-g(a)}\le17K_+\abs{x-a}.
\end{equation}
By convexity the same estimate holds for the linear interpolation
between sites. It controls differences measured from an endpoint
but gives no such bound on individual slopes in the interior.

\subsection{A signed energy estimate}

The choice of interpolation weight suggests the potential. Ignoring
rounding in \eqref{eq:fixed}, a slope $\sigma$ changes by
$\theta w(\sigma)u$, where $w(\sigma)=1-\sigma^2/M^2$. We want the
first-order energy change to be $\theta\sigma u$, because the sum of
these signed slopes weighted by core lengths is an endpoint difference.
We are thus led to solve $\mathcal E'(\sigma)w(\sigma)=\sigma$
with $\mathcal E(0)=0$, which gives
\[
     \mathcal E(s)=-\frac{M^2}{2}\log(1-s^2/M^2),\qquad \abs s<M .
\]
For each installed rule, at any time during its lifetime, we will show
\begin{equation}\label{eq:affenergy}
       \sum_{e\subset I}\abs e\,(\mathcal E(s_e)-\mathcal E(\sigma_e))
                    \le\frac{11}{4}K_+^2L .
\end{equation}
A single application of this estimate will cover every innovation
during the rule. The logarithm enters only the analysis.

The expansion of the logarithm requires a rounding error small
relative to the weight itself. The factor in \eqref{eq:wall} applies
once over an entire lifetime, and each edge belongs to a base at
most once per level. A base has length at least one and at most
the diameter of $X$, which is at most $m$. Since $\lambda^{23}>2$,
there are at most $1+23\log_2 m$ such levels.
Starting at slope zero and using $(1-1/1024)^{23}\ge1/2$ gives
$w_e\ge1/(4m)$ whenever a slope is saved. Thus rounding down by
at most $1/J$ gives the relative error bound
\[
             0\le1-\widehat w_e/w_e\le4m/J\le1/(1024M).
\]
For the expansion on a single edge, it is convenient to absorb
the relative error into $v=\theta(\widehat w/w)u$ and write the
new slope as $s=\sigma+wv$. Factoring $w$ out of $1-s^2/M^2$
then gives
\[
 \mathcal E(s)-\mathcal E(\sigma)
     =-(M^2/2)\log(1-z),\qquad z=(2\sigma v+wv^2)/M^2 .
\]
Since $\abs v\le\abs u$, \eqref{eq:fixed} and $M\ge12288K_+$
imply $\abs z<1/1000$. The series tail after the linear term is
bounded above by
$z^2/(2(1-\abs z))\le0.501z^2$. Separating the linear term in $u$
from the rounding and quadratic errors gives
\[
 \mathcal E(s)-\mathcal E(\sigma)
 \le \sigma\theta u+\frac{K_+}{256}\abs u+
      \left(\frac{w}{2}+1.01\frac{\sigma^2}{M^2}+0.001\right)
         \theta^2u^2 .
\]
Indeed the linear rounding error is at most $\abs u/1024$, and
$0.2505(2a+2.28/12288)^2\le1.01a^2+0.001$ for $0\le a=\abs\sigma/M\le1$.
In the length-weighted sum the quadratic coefficient is at most
$N/2+0.04L$ by $\theta^2\le\theta$, \eqref{eq:install} and
$1.01/32+0.001+1/(2J)<0.04$.

The remaining linear term is where the signs of the slopes matter.
The sum
$\sum_e\abs e\,\sigma_e\theta_e$ is the difference of the initial
linearly interpolated $g$ between the two ends of the core. By
\eqref{eq:endpoint} at installation, it differs from $G_0$ by at most
$34\tau K_+L$. At the other end of the calculation, the current
endpoint bound and the cost of replacing endpoints give
$\abs{G_0+Nu}\le(1+2\tau)K_+L$ by \eqref{eq:fixed}. To exploit this
bound we combine the main linear and quadratic terms in the form
\[
       G_0u+Nu^2/2=(G_0+Nu)u-Nu^2/2 .
\]
Since $N\ge cL$, the negative term absorbs the remaining quadratic
error. With $v_*=\abs u/K_+$, the energy increase divided by $K_+^2L$
is at most
\[
 (1+36\tau+1/256)v_*-(c/2-0.04)v_*^2
   \le \frac{(1+36\tau+1/256)^2}{4(c/2-0.04)}<\frac{11}{4}.
\]
Taking absolute values edge by edge would have lost the endpoint
difference and with it this cancellation.

\subsection{Installing the next rule}

When a fresh base $I$ forms, all previous bases meeting its edges
lie inside it, at strictly lower levels and with disjoint interiors
at each level. Indeed, gaps merge only with neighbors, and any
constituent already at the new level would have kept its rule. The
energy bound \eqref{eq:affenergy} can therefore be summed once per
earlier base, up to the merger instant for constituents still in use.
Edges in extensions contributed no change while frozen.

A count starting at the smallest gap in $X$ would depend on the
spread of the sites. Each elementary edge $e\subset I$, however,
first appears at its own level $\ell_{\rm sc}(\abs e)$. Charging
each earlier base to its edges bounds the total length of those
bases by
\[
 \sum_{e\subset I}\abs e\,
       \bigl(\ell_{\rm sc}(L)-\ell_{\rm sc}(\abs e)\bigr)\le L D(X).
\]
Telescoping from zero initial energy bounds the energy saved on $I$
by $(11/4)K_+^2 L D(X)$. Since $\mathcal E(s)\ge s^2/2$ and
$D(X)<23(1+j(X))$, the choice of $M$ implies
\[
 \frac1L\sum_{e\subset I}\abs e(1-\widehat w_e)
       \le\frac{11K_+^2D(X)}{2M^2}+\frac1J
       \le\frac{11\cdot23}{2\cdot64^2}+\frac1{4096}<\frac1{32}.
\]
After removing the two end strips of length $\tau L$ each, we still
have $N\ge cL$.

For the remaining strict inequality in \eqref{eq:install}, the
slopes start at zero and stay fixed during drift. At innovations,
\eqref{eq:wall} keeps slopes on existing bases strictly below $M$
in magnitude, while edges in extensions and exterior edges receive
equal increments at both ends. All three bounds therefore hold
when the new rule starts. This argument applies to each deletion in
the prescribed order even when several occur at the same instant.
With the induction complete we may end the chain with any trial
price. The slope bound and \eqref{eq:dom} give the two assertions
of Lemma~\ref{lem:affine}.
\end{proof}

\subsection{Lifting on arbitrary finite subsets of the line}

The geometric estimates require only that elementary gaps have
length at least one and that the diameter be at most $m$. For two
or more real sites we translate the left endpoint to zero and divide
both distances and prices by the minimum gap. With $m$ the ceiling
of the rescaled diameter and $j$ computed on the rescaled set, the
construction applies unchanged. The common state argument after
Lemma~\ref{lem:affine} then gives a martingale. Scaling back preserves
its Lipschitz bound, and the gap proportions never changed. By
\eqref{eq:levelcount} the loss is $O(\sqrt{1+\mathcal H(X)})$,
proving the upper bound in Theorem~\ref{lem:lift}. For a singleton
the identity row suffices throughout.

\section{Real coordinates and virtual matchings}\label{sec:budget}

The lift works at real coordinates, but the computation of fractional
decisions in Section~\ref{sec:oracle} uses an integer grid. A second
grid policy, based on a binary partition, gives a smaller constant
over a wide range of input sizes. We analyze it first and then show
how either policy can serve real requests without knowing the eventual
optimum. In what follows
$g=\ceil{\log_2 a}$ and $h=\ceil{\log_2 n}$.

\subsection{A randomly shifted binary partition}\label{sec:binary}

A single random translation lets us compare separations in a binary
tree with distance on the line. For $s=\ceil{\log_2 m}$ the translation
is a uniform integer in $\{0,\ldots,2^s-1\}$. All levels use this same
offset for the nested half-open cells of lengths
$2^s,2^{s-1},\ldots,1$. The root at depth zero covers $[0,m]$, which
meets at most two top cells, and repeated coordinates share a leaf.

A request first uses the supply at its leaf. Any unsatisfied demand
travels up the path to the root, taking as much as possible from each
sibling subtree it encounters. Within such a subtree the incoming
mass is external to both children. It divides equally between them
until one runs out, after which the other takes the balance.

To compare the online and offline costs, we count demand crossing
cell boundaries on a full input. At depth $j$ let $I_j$ be the
total demand served outside its own cell. Every matching must send
at least $D_j$ units outside, where $D_j$ is the sum over cells of
the positive part of final demand minus initial supply. If $X_j$ is
the flow between siblings at depth $j$, then $I_0=0$ and
\[
             I_j=I_{j-1}+X_j,\qquad X_j\le D_j+I_{j-1}/2.
\]
To see the inequality, in each parent only the first exhausted child
can send demand across. It cannot previously have served its sibling,
and up to exhaustion it has received at most half the parent's external
intake. Thus its unsatisfied local demand is at most its positive
deficit plus this intake. The argument also covers initially empty
children and simultaneous exhaustion.

A pair first separated at depth $j$ costs at most the parent diameter
bound $W_j=2^{s+2-j}$ for $1\le j\le s+1$. Since these weights halve,
summing the recurrence and then the bound for $X_j$ gives
\[
 \sum_j W_j I_j\le\sum_j W_jD_j+\tfrac34\sum_j W_j I_j,\qquad
 \sum_j W_j X_j\le2\sum_j W_j D_j .
\]
For a fixed offline matching, a pair at integer distance $z$ is
separated at depth $j$ with probability at most $2z/W_j$, by
uniformity modulo the cell length. Thus $\E[W_jD_j]\le2\OPT_{\rm grid}$
at each depth. Summing over depths yields expected cost
at most $4(s+1)\OPT_{\rm grid}$. Completing a comparison injection at
its unused servers gives the same estimate for each fixed prefix.
Only the marginal distribution of the offset at each depth entered
the proof. Since the input determines group membership and budget
lifetimes, we may share the \emph{same} offset across all groups and
budgets and add their expected costs.

\subsection{How a budget determines the grid}\label{sec:grid}

An upper bound $B$ on the current prefix optimum tells us which
servers can serve a request and how finely we must round coordinates.
To track this optimum, let $b_t$ be the minimum cost of injecting the
first $t$ requests into the original labels. The sequence starts at
$b_0=0$ and is nondecreasing. For sorted requests $u_1\le\cdots\le u_t$
and sorted servers, uncrossing lets us either skip the last server
or match it to the last request. The resulting recurrence is
\[
 D(i,j)=\min\{D(i,j-1),\,D(i-1,j-1)+\abs{u_i-s_j}\}
\]
with $D(0,j)=0$ and $D(i,j)=+\infty$ for $j<i$. Computing
$b_t=D(t,n)$ takes $O(n^2)$ work including sorting, and backtracking
with fixed ties gives an optimal injection. While $b_t=0$, the
multiplicities allow an exact match at every arrival.

A virtual matching with budget $B>0$ serves only prefixes with
$b_t\le B$. It groups consecutive servers across gaps of length at
most $2B$ and extends each group interval by $B$ on either side.
The extended intervals are disjoint, and an interval for $q$ labels
has width at most $2qB$. Every edge of an optimal prefix injection
has length at most $B$, so each request lies in the extended interval
of the group that serves it. In particular, no such group receives
more than $q$ requests.

Within each interval we round down from its left endpoint with mesh
$\Delta=B/(2^{23}n)$. The resulting indices lie between zero and
$2^{24}qn\le m$. Although each group serves at most $q$ arrivals, it
uses the global parameters $n,m,Q,s$, $R=nm$, $\rho=1/(64nR)$ and
accuracy $1/n$. In particular all groups and budgets share the same
pool mesh.

The binary policy uses rounded requests directly. For the affine
policy the set $X$ consists of exactly the rounded supply sites.
Each rounded request is served at its own grid coordinate, with
prices evaluated using $\eta_r$ from Section~\ref{sec:oracle}.
The group determines its own $M,J$, with $M\le M_g$ by
\eqref{eq:levelcount} since $p\le a$. Both policies resolve removals
at a rounded site in a fixed order of remaining original labels.

When we change budgets, the new grid must account for requests
already served. The binary computation does so by privately replaying
them. For the affine computation, \eqref{eq:inv} lets us avoid those
price queries. We start from an optimal real injection of the earlier
prefix, remove the assigned labels in each group and initialize the
invariant with the rounded injection. Both methods leave the physical
assignments intact.

At a served prefix with $b=b_t\le B$, rounding both ends down changes
the length of a comparison edge by at most $\Delta$. Thus the rounded
optimal injections, restricted to their respective groups, cost at most
$b+n\Delta$ in real units altogether. The same bound applies to the
initial injections by monotonicity of $b_t$. For the affine policy
the errors $q/n$ in \eqref{eq:prefixcost} sum to one grid unit over
the groups. Returning to the original labels costs at most another
$n\Delta$. With $M_{\max}$ the largest local $M$ in the budget, the
expected costs including initialization are therefore bounded by
\begin{equation}\label{eq:virtual}
 \begin{aligned}
 \text{binary}\quad &4(s+1)(b+n\Delta)+n\Delta,\\
 \text{affine}\quad &(M_{\max}+4)(b+n\Delta)+2n\Delta .
 \end{aligned}
\end{equation}

\subsection{Sixteen simultaneous budgets}\label{sec:rotation}

When the optimum outgrows a budget, the new computation can require
a completely different pool of unused servers. Averaging several
computations spreads the cost of replacing one pool over all of
them. Sixteen successive powers of two give the factor $5/4$ proved
in Section~\ref{sec:implementation} while keeping the largest budget
within a factor $2^{16}$ of the current optimum.

At the first positive $b_t$ the list of budgets is
$b_t,2b_t,\ldots,2^{15}b_t$. Each new computation starts on the
earlier prefix as above. On subsequent arrivals, if the current list
is $d,2d,\ldots,2^{15}d$, the following update precedes service.
\begin{itemize}
 \item If $b_t>2^{16}d$, the whole list expires and a new list starts
 at $b_t$.
 \item Otherwise, as long as the smallest budget is below $b_t$, it
 expires and we append twice the current largest budget, with the same
 initialization rule.
\end{itemize}
In the second case the first appended budget already covers $b_t$,
so even equality $b_t=2^{16}d$ requires at most sixteen replacements.
Expired positive budgets at least double in order and each is below
the final optimum. They therefore sum to at most $2\OPT$ on any fixed
input ending at the prefix under consideration.

After a full restart the largest budget is $2^{15}b_t$. After a
rotation it is $2^{16}$ times the last budget removed, which was
below $b_t$. Without a replacement the bound $2^{16}b_t$ persists
by monotonicity. Thus $n\Delta=B/2^{23}\le b/128$ at each service,
including the last one before a budget expires.
Substitution in \eqref{eq:virtual} with $s\le2h+24$ bounds expected
cost by $Lb$ with the respective values
\begin{equation}\label{eq:costs}
 \begin{aligned}
 L_{\rm tree}&=4(2h+25)\tfrac{129}{128}+\tfrac1{128},\\
 L_{\rm aff}&=(M_g+4)\tfrac{129}{128}+\tfrac2{128}.
 \end{aligned}
\end{equation}

\section{Irrevocable assignments on the original labels}\label{sec:implementation}

The virtual matchings can disagree about which labels are still free.
The distance between their average pool and a single ordered pool
will pay for this disagreement. We remove a contiguous unit from the
ordered pool at each arrival, so that one random offset suffices to
choose an unused label on every step.

\subsection{Transport during service and replacement}

We measure the discrepancy by $W(A,\bar A)$, where $A$ is the
ordered fractional pool to be rounded and $\bar A$ the average
remaining virtual pool. Both start with the original labels. During
the zero-cost prefix we may regard the virtual matchings as sixteen
copies of the same exact matching.

For a request $r$, let $w$ be the average virtual unit removed.
We couple $A$ in increasing order to $\bar A$ just before service.
Taking the required mass from the coupled entries of each virtual
label in order identifies a unit $z$ of $A$ paired with $w$. The
remaining coupling is feasible, so the triangle inequality on the
removed mass gives
\[
        d_r(z)+W(A-z,\bar A-w)\le d_r(w)+W(A,\bar A).
\]

The pieces of $z$ may be scattered, but bringing them closer to $r$
can pay for making the removal contiguous. On each side of $r$,
counting ties on the left, we take the nearest mass of the same
size as the part of $z$ on that side. The resulting unit $y$ consists
of a suffix on the left and a prefix on the right. Ordered pairing
places each piece of $y$ between the corresponding piece of $z$ and
$r$, whence
$d_r(y)+W(y,z)\le d_r(z)$. The cumulative imbalance formula gives
$W(A-y,A-z)=W(y,z)$. The saving in service cost thus pays for
the change in potential, giving by the triangle inequality
\begin{equation}\label{eq:service}
        d_r(y)+W(A-y,\bar A-w)\le d_r(w)+W(A,\bar A).
\end{equation}

When a budget expires, $\bar A$ changes even before the next service.
To bound the resulting increase in potential we extend the configuration
distance comparison of Antoniadis, Coester, Eli\'a\v{s}, Polak and
Simon~\cite{ACEPS} to fractional pools. The old and new computations
start from the same supply, so the cumulative imbalances of their
remaining pools are the negatives of those of their used pools.
The two transport distances are therefore equal. Coupling the used
pools through the common past requests bounds this distance by the
sum of the two prefix costs. Averaging this coupling with the identity
couplings for the unchanged computations bounds the increase by one
sixteenth of that sum. The same comparison covers the first replacement
of the exact policies.

For computation $i$ let $C_i$ be its cost through its last service,
including the amount $R_i$ spent on earlier requests at initialization
by replay or injection. The service inequalities charge only
$C_i-R_i$, while the replacement introducing $i$ charges $R_i$ once.
Thus all initialization terms cancel. Summing \eqref{eq:service}
with the replacement bounds, starting from potential zero and
dropping the nonnegative final potential, gives
\[
 \begin{aligned}
 16\cost_{\rm frac}
 &\le \sum_i(C_i-R_i)+\sum_i R_i+\sum_{i\ {\rm expired}} C_i\\
 &=\sum_{i\ {\rm surviving}} C_i+2\sum_{i\ {\rm expired}} C_i .
 \end{aligned}
\]
The sixteen survivors each count once. The last prefix optimum of an
expired computation is at most its budget, and the expired budgets
sum to at most $2\OPT$. The input alone determines these prefixes,
so we may apply \eqref{eq:costs} to each term and obtain
\begin{equation}\label{eq:factor}
       \E\cost_{\rm frac}\le\frac{16+2\cdot2}{16}L\OPT
                                 =\tfrac54 L\OPT .
\end{equation}
All replays concern virtual pools only. For a prefix ending at $b_t=0$
the physical matches are exact and the bound holds directly.

\subsection{A common mesh and a single shift}

The affine removals all have denominator dividing $Q$. For the binary
policy the corresponding fact is that a node at depth $j$ has
remaining capacity in multiples of $2^{-j}$. Indeed, at a parent on
the request path, let $U$ contain the request and let $V'$ be its
sibling. In terms of pre-request capacities the spill to $V'$ is
\[
                \min\{\operatorname{cap}(V'),(1-\operatorname{cap}(U))_+\}.
\]
This is a multiple of the children's mesh size, as is the amount
taken from a path child, its capacity capped at one. Off the path,
an external amount in the parent's mesh splits equally, clipped at
the child capacities, so the parts again lie on the children's mesh.
Induction from integral supply gives denominator dividing $2^{s+1}$
at the leaves.

The average pool, the ordered coupling, its splits and the contiguous
removals therefore have a common denominator
\[
 Q^*=\begin{cases}
        16\cdot2^{s+1}&\text{for binary partitions},\\
        16Q&\text{for affine prices}
      \end{cases}
\]
since after averaging we use just sums, differences and minima.
A common quantile offset also appears in the rounding of line
$k$-server configurations by Dehghani et al.~\cite[\S5.1,
Lemmas~10--11 and Theorem~12]{DEL}. Here the mark selected at each
step must still belong to an unused original label.

We lay out the sorted labels as consecutive half-open unit intervals.
An independent offset $\xi$ is drawn uniformly from
$\{0,1/Q^*,\ldots,1-1/Q^*\}$. Each of the marks
$\xi,\xi+1,\ldots,\xi+n-1$ carries the label of its initial interval.
A prescribed deletion $[\gamma,\gamma+1)$ contains exactly the mark
$\xi+\ceil{\gamma-\xi}$. The algorithm assigns its label and closes the gap
by shifting the suffix left by one. The surviving marks still form
a unit lattice with the same offset and stay on their original labels.
A used label may retain fractional mass, but its only mark is gone.

For example, the equal mixture for the request at $1$ between $0$
and $2$ removes half of each label. In the ordered pool this is
$[1/2,3/2)$, which contains the left mark for $\xi\ge1/2$ and the
right mark otherwise. Rounding the mixture thus recovers the fair
coin of the introduction. This calculation illustrates the affine
rule, although at $n=2$ the policy of Section~\ref{sec:policy}
chooses the simpler deterministic rule.

For any fixed input, conditional on the virtual randomness, the
fractional trajectory is independent of $\xi$. Hence $(\xi-\gamma)\bmod1$
is uniform on the mesh, and each deleted piece supplies the mark
with probability equal to its length. Summing the expected service
costs transfers \eqref{eq:factor} to the physical matching. Observed
labels can reveal information about $\xi$, so the argument gives no
conditional guarantee against adaptive requests.

\section{The competitive bounds}\label{sec:bounds}

Both grid policies now give irrevocable assignments. Because the
constant in the affine bound is large, we compare it with the binary
bound and the classical deterministic prefix bound before play.
The crossover to the affine policy is of theoretical interest only.
The point to check in Section~\ref{sec:geometry} is that this choice
based on counts alone preserves the guarantee for the actual gaps.

\subsection{Explicit bounds for placements and capacities}\label{sec:explicit}

For $a\ge2$ recall that $g=\ceil{\log_2 a}$ and $h=\ceil{\log_2 n}$.
Let $k=\floor{\log_2(a+1)}$ and, for $j\ge0$, define
\[
 V_j=\tfrac54\left((M_j+4)\tfrac{129}{128}+\tfrac2{128}\right)
\]
with $M_j$ as in \eqref{eq:rates}. For every placement $S$ of the
prescribed positive integer capacities, the explicit bounds are
\[
       \max\{2,\sqrt{\mathcal H(S)}/34\}
             \le \rho(S)\le C\sqrt{1+\mathcal H(S)}
\]
where one may take $C=85\,000\,000$. In the worst case over placements,
\[
 \max\{2,\sqrt{6(k+2)}/8\}\ \le\ \rho(\mathbf c)\ \le\
 \min\{V_g,20651\sqrt h,\ 68h^{7/8},\ 47h^{9/10}\}.
\]
All upper bounds hold simultaneously in expectation on every fixed
prefix for the policy in Section~\ref{sec:policy}.
Section~\ref{sec:lower} proves the lower bounds, the second already
at equal spacing. Since
$\mathcal H(S)\le\log_2(a-1)$, these inequalities give all three
orders in Theorem~\ref{thm:main}, taking $a=n$ with unit capacities
for the worst-case lower bound in $n$.

\subsection{The online policy}\label{sec:policy}

The algorithm orders the labels by position, breaking ties by input
order. With one site it assigns them in that order throughout.
Otherwise the first step below is performed once before play, and
each arrival begins at the second step.

\begin{enumerate}
\item \emph{Choice of rule.} The algorithm compares the deterministic,
binary and affine guarantees
\[
     2n-1,\qquad U(h)=\tfrac54 L_{\rm tree},\qquad V_g=\tfrac54 L_{\rm aff},
\]
and chooses the first minimum. In either randomized branch the
ordered pool $A$ starts with all labels and the offset $\xi$ is
uniform on the $1/Q^*$ mesh in $[0,1)$. The binary branch also
draws one independent partition offset shared by all groups and
budgets.

\item \emph{Prefix optimum.} On arrival of $r_t$ the algorithm computes
$b_t$ as in Section~\ref{sec:grid}. The deterministic rule assigns
the first unused label whose addition to the labels already used
gives sorted matching cost $b_t$. In either randomized branch, if
$b_t=0$ the algorithm removes the last unit at $r_t$ from $A$ and
assigns its label. Only a randomized branch with $b_t>0$ proceeds
to the remaining steps.

\item \emph{Budgets.} At the first positive $b_t$, or if $b_t$ exceeds
$2^{16}$ times the smallest budget, the list starts anew at
$b_t,2b_t,\ldots,2^{15}b_t$. Otherwise each budget below $b_t$ in
turn is replaced by twice the current largest, as in
Section~\ref{sec:rotation}. Each new budget $B$ separates groups
at gaps longer than $2B$ and uses mesh $B/(2^{23}n)$. On these
grids the binary rule privately replays the first $t-1$ requests
and the affine rule initializes from an optimal real injection of
that prefix. Neither operation changes $A$.

\item \emph{Virtual service.} We denote by $\bar A$ the average
virtual pool after any replacements and before service. In each
budget only the group whose extended interval contains $r_t$ serves
the rounded request. The binary rule follows the tree of
Section~\ref{sec:binary}.
The affine rule mixes the price responses of Section~\ref{sec:oracle}
from the same old support and rounds the mean cumulative masses of
the remaining pool. Compression for the updated signed mass leaves
at most $p+1$ states in a group of $p$ sites. Both rules resolve
removals at a site in label order.

\item \emph{Transport and assignment.} The increasing-order coupling
from $A$ to $\bar A$ identifies the unit $z$ paired with the average
virtual removal $w$. Moving the two parts of $z$ towards $r_t$ as in
\eqref{eq:service} gives the interval $[\gamma,\gamma+1)$ in $A$,
where $\gamma=\sum_{i:s_i\le r_t}(A_i-z_i)$. The algorithm assigns the
original label at $\xi+\ceil{\gamma-\xi}$, deletes the interval and
closes the gap.
\end{enumerate}

The last two guarantees in the comparison follow from
\eqref{eq:costs} and \eqref{eq:factor}. The deterministic rule of
Kalyanasundaram and Pruhs~\cite{KP} and Khuller, Mitchell and
Vazirani~\cite{KMV} relies on a nesting property of prefix optima.
Inductively, suppose a private optimum on the old prefix uses exactly
the labels already assigned. In its alternating decomposition with
any new optimum, the path from $r_t$ ends at a previously unused
label. Off this path we can restore the old injection without increasing
cost, since an improvement on any such component would have improved
the old optimum. Thus at least one extra label passes the sorted
matching test. For any passing label the alternating path joins it
to $r_t$, bounding the cost of the new physical match by $b_t+b_{t-1}$.
Summing over a prefix and using $b_0=0$ and monotonicity of $b_t$
gives at most $(2n-1)$ times the prefix optimum.

\subsection{Uniform bounds in the number of labels}

The comparison in the first step uses only the three rational
guarantees. To estimate their minimum as a function of $h$, we
can use the deterministic guarantee for $h\le5$. It is at most
three for $h=1$ and at most $63$ for $2\le h\le5$. For
$6\le h\le h_0=2^{22}$ we use the binary guarantee
\[
   U(h)=\tfrac54\left(4(2h+25)\tfrac{129}{128}+\tfrac1{128}\right).
\]
For $0<\alpha<1$, the function $U(h)/h^\alpha$ is a positive sum
of exponentials of $\log h$, hence convex in $\log h$. At both $6$
and $h_0$ the ratios for $\alpha=1/2,7/8,9/10$ are respectively
below $20651,68,47$, as is seen by raising to powers $2,8,10$.
The same inequalities follow throughout this interval.

For $h>h_0$ we have $M_g\le16384\cdot1.0005\sqrt h$, since
$g\le h$, $12288<64\sqrt{h_0}$ and
$\sqrt{1+1/h_0}+1/2048<1.0005$. Substitution into the expression
for $V_g$ gives
\[
 \frac{V_g}{\sqrt h}
 \le \frac54\left[\left(16384\cdot1.0005+\frac4{2048}\right)
                    \frac{129}{128}+\frac2{128\cdot2048}\right]<20651 .
\]
At $h_0$ both $68h^{3/8}$ and $47h^{2/5}$ exceed $20651$ and both
increase thereafter. Thus the single initial choice satisfies all
three estimates as well as the bound $V_g$.

\subsection{The bound for the original gaps}\label{sec:geometry}

Rounding can turn an arbitrarily small gap into an edge of length
one, so we cannot compare the gap proportions one at a time. Two
consecutive rounded edges, however, span at least two grid units,
and rounding changes the distance between their outer endpoints by
less than one.

In any interval between rounded sites of a group, a single edge has
entropy zero. If there are at least two edges, we pair consecutive
ones into blocks, taking the last three together when the number
is odd. The entropy within a block is at most $\log_2 3$ bits. Each
block boundary has an original representative that we use on both
sides. In grid units, if $b_i$ are the rounded block lengths and
$B'$ their total, then
$b_i\ge2$ and $B'\ge2$. Each true length differs by less than one,
as does the total. Hence the true proportions $q_i$ and rounded
proportions $p_i=b_i/B'$ satisfy
\[
                 q_i\ge (b_i-1)/(B'+1)\ge p_i/3 .
\]

\begin{samepage}
By concavity, $\sum_i p_i\log_2(q_i/p_i)\le\log_2\sum_i q_i=0$.
We can therefore bound the base-two entropy $H(p)$ by replacing
$\log_2(1/p_i)$ with $\log_2(1/q_i)$ in the sum. Since $p_i\le3q_i$
and grouping original gaps into blocks only decreases entropy,
\[
   H(p)\le\sum_i p_i\log_2(1/q_i)
       \le 3H(q)\le3\mathcal H(S).
\]
\end{samepage}

Adding back the mean entropy within blocks yields
$\mathcal H(X)\le\log_2 3+3\mathcal H(S)$ in every rounded group.
Combining this with \eqref{eq:levelcount} gives
$j(X)\le 2+3\mathcal H(S)$ and hence
$\ceil{\sqrt{1+j(X)}}\le3\sqrt{1+\mathcal H(S)}$.
In particular, the largest local constant in every budget satisfies
$M_{\max}\le256\cdot12288\sqrt{1+\mathcal H(S)}$. Applying
\eqref{eq:virtual} and \eqref{eq:factor} with this local bound gives
the affine rule a ratio at most $4\,000\,000\sqrt{1+\mathcal H(S)}$.

For $h\ge2^{23}$ the estimates above give
$V_g\le20651\sqrt h<10h<U(h)$ and $V_g<2n-1$, so the policy selects
the affine rule. For smaller $h$ we can bound the chosen guarantee
by $U(2^{23})<85\,000\,000$, proving the asserted estimate for
every fixed $S$.

In particular the ratio stays bounded for successive powers of two.
On any $b$ consecutive gaps the proportions form a truncated geometric
distribution, whose entropy is
$\log_2(1-2^{-b})+\sum_{i=1}^b i2^{-i}/(1-2^{-b})<2$
because its mean index is below two.

\subsection{Random bits}

The deterministic option uses no bits. The binary rule uses $s$ bits
once for all partitions and $s+5$ independent bits for the label
shift, totaling $2s+5\le4h+53$. The affine rule uses only the shift,
with $\log_2(16Q)\le4h+34$ bits. Both meshes have power-of-two
denominators, so no rejection sampling is needed. This accounts for
all randomness in Theorem~\ref{thm:main}. We defer the work and bit
complexity bounds to Section~\ref{sec:work}.

\section{Lower bounds for matching and lifting}\label{sec:lower}

The upper bound charges a gap only at scales large enough to contain
it. For the converse we build a tree of intervals whose total length
counts these scales. Each internal interval supplies one request.
The online cost grows with the total length, whereas the offline cost
depends on the square root of an integrated second moment. We first
isolate the part of the configuration on which to make these requests.

A finite competitive ratio without additive loss forces exact service
almost surely on any prefix admitting a zero-cost injection. Indeed,
the prefix can be completed at the unused labels to give a full input
of zero optimum. By requesting the surplus at each site we can
therefore leave one label at each site of any chosen subset and
exhaust every other label. The identities of the surviving labels
may be random, but their positions are fixed. All subsequent draws
will be independent of the past, and the offline matching can use
the same zero-cost prefix.

In particular we may leave just two sites and repeat the example
from the introduction. The first hard request is their midpoint.
The second is at a site where the policy serves that midpoint with
probability at least $1/2$. Its location is fixed from the policy
law before play, independently of the realized first choice.
The expected cost is at least twice the optimum, so $\rho(S)\ge2$.

\subsection{A hard distribution for each configuration}\label{sec:swap}

The two-site argument settles the case $H=\mathcal H(S)=0$.
For $H>0$ we choose an interval of length $L$ attaining $H$
and retain one server at each site strictly inside it. Recursively
splitting at the interior site nearest the midpoint, with ties to
the left, gives a binary tree whose leaves are the elementary gaps.
Each interior site splits exactly one interval, so there are just
enough servers for one request per internal node.

With $\mathcal L=\sum_{I\ {\rm internal}}\abs I$, the estimates
we shall prove for this distribution are
\[
 LH\le\mathcal L,\qquad
 \E\OPT\le\sqrt{L(L+\mathcal L/4)},\qquad
 \E\ALG\ge(\mathcal L-40L)/64 .
\]
Thus $\mathcal L/L$ plays the role of the number of rounds in an
equally spaced instance.

Even with four sites the sampling law inside each interval matters.
On $0,3,4,8$ the root splits at $4$ and its left child at $3$.
Uniform draws in $[0,8]$ and $[0,4]$ give expected counts
$(9/8,3/8,1/2)$ in the three gaps. After rounding each draw to the
left endpoint of its gap, a cut in the first gap has expected demand
$9/8$ on the left and no retained server there. Exchanging the two
children's shares of the parent mass at every split leaves the root
distribution unchanged but puts only $1/4$ of the mass from $[0,4]$
in the first gap. The counts become $(5/8,7/8,1/2)$.

More generally, let $U_I$ be uniform probability measure on $I$.
If the two children $I_1,I_2$ have relative lengths $p,1-p$,
exchanging their coefficients in $U_I=pU_{I_1}+(1-p)U_{I_2}$ gives
\[
  \nu_I=(1-p)U_{I_1}+pU_{I_2},\qquad
  U_I+\nu_I=U_{I_1}+U_{I_2}.
\]
On summing over the internal nodes, the intermediate uniform
measures cancel and we obtain
\begin{equation}\label{eq:swap}
      \sum_{I\ {\rm internal}}\nu_I
          =\sum_{e\ {\rm leaf}} U_e-U_{\rm root}.
\end{equation}
We draw independently from each $\nu_I$ and round to the left endpoint
of the elementary gap containing the draw. Endpoint conventions on
null sets are immaterial. The requests arrive in increasing order of
interval length with fixed ties, and all can be drawn before play.

For a cut at $x$ let $Z(x)$ count rounded requests minus retained
servers at or to the left of $x$. If $x$ lies inside the $j$th gap
from the left, the rounded leaf measures count $j$ requests there
against $j-1$ servers. With $d_i$ the gap lengths in order, subtracting
the rounded root measure in \eqref{eq:swap} gives
\[
     \E Z(x)=1-\frac{1}{L}\sum_{i\le j}d_i,\qquad
     \abs{\E Z(x)}\le1 .
\]
Sorted matching costs the integral of $\abs{Z(x)}$, so we must also
control the fluctuations about this mean. Each independent draw
contributes variance at most $1/4$, supported on its own interval
even after rounding. Integrating over the root interval yields
\[
  \int \E[Z(x)^2]\,dx
      =\int(\E Z(x))^2\,dx+\int\operatorname{Var}(Z(x))\,dx
      \le L+\mathcal L/4 .
\]
The initial zero-cost requests can be matched separately, so
Cauchy--Schwarz over cuts and draws gives
\begin{equation}\label{eq:swapopt}
   \E\OPT\le \sqrt{L(L+\mathcal L/4)} .
\end{equation}

The exchange that makes the offline estimate possible can leave
very little density on the longer child of a split. To obtain an
online lower bound we need enough total length in intervals whose
two children have comparable lengths. Expanding $\log_2(L/\abs e)$
along each leaf path gives
$LH=\sum_I\abs I\,h_2(p_I)\le\mathcal L$, where $p_I$ is the left
child's share, $h_2$ is binary entropy and the sum is over internal
nodes. We call a split balanced if each share is at least $1/4$.
At an unbalanced split the chosen site lies outside the middle
half of $I$. Since it was nearest the midpoint, a single elementary
gap covers that half and has the chosen site as an endpoint. We
can charge $\abs I$ to this gap at a cost of less than twice its
length. Each endpoint can incur the charge only once, since a site
splits just one interval. Thus the total length $B$ of balanced
intervals is at least $\mathcal L-4L$.

The longer child of a balanced split has at most three quarters
of the parent's length. We use this ratio to group the intervals
by scale and compare all requests at one scale with a common pool
of servers. For $w_j=(3/4)^j L$, $j\ge0$, bucket $j$ consists of
all internal intervals of length in $(3w_j/4,w_j]$. Since shorter intervals
are served first, just before a nonempty bucket the pool has size
\[
              R_j=\#\{I\text{ internal}:\abs I>3w_j/4\}.
\]
We condition on the past and the algorithm's independent random
tape. Measuring all distances to this fixed pool can only decrease
the cost, since servers disappear as requests arrive. The balanced
intervals in the bucket have no descendants in it and therefore
have disjoint interiors. On their union, of length $B_j$, the
combined density before rounding is at least
$1/(3w_j)$ because the smaller child has at least a third of the
length of the larger.

A region of length $b$ assigned to one point contributes at least
$b^2/4$ to the distance integral, with equality for an interval
centered there. Partitioning the union by the nearest of the $R_j$
servers and applying Cauchy--Schwarz gives a distance integral of
at least $B_j^2/(4R_j)$. Since the future draws are independent of
the pool, the density bound gives expected cost at least
$B_j^2/(12w_jR_j)$ before rounding.

Rounding can reduce the cost by at most the distance moved. Over
all requests the expected sum of these distances is at most
$\sum_e\abs e/2=L/2$ by \eqref{eq:swap}. Each internal interval
contributes to $\sum_j w_jR_j$ only at widths below $4\abs I/3$,
whose sum is at most $16\abs I/3$. Since $\sum_j B_j=B$, a second
application of Cauchy--Schwarz over nonempty buckets gives
\[
 \E\ALG\ge\sum_j\frac{B_j^2}{12w_jR_j}-\frac L2
   \ge\frac{B^2}{64\mathcal L}-\frac L2
   \ge\frac{\mathcal L-40L}{64}.
\]
The last step uses $B^2/\mathcal L\ge2B-\mathcal L$ and the balanced
length bound.

For $z=\mathcal L/L\ge1024$, we have $z-40\ge0.96z$ and
$\sqrt{1+z/4}\le0.51\sqrt z$. Comparing with \eqref{eq:swapopt}
gives a ratio of expected costs at least $\sqrt z/34\ge\sqrt H/34$.
For $z<1024$ the entropy term is less than one. Averaging a
fixed-input guarantee over this finite law now proves the
fixed-placement lower bound. The cost estimates on the retained
servers alone apply even to a policy designed for this law.

\subsection{Equally spaced sites and explicit constants}

At equal spacing the intervals of a given scale tile the whole
segment. In a discrete version of the construction of Peserico
and Scquizzato~\cite{PS}, we can therefore estimate a whole round
against the same pool with just two extra endpoints. We also gain
in the offline estimate by averaging the variance over the cut
position within each cell.

With $k=\floor{\log_2(a+1)}$ and $N=2^k$, we may assume $k\ge2$
because the two-site bound covers $k=1$. We place the sites at
$1,\ldots,a$ and leave one server at each of $1,\ldots,N-1$ after
the zero-cost prefix.
In round $j=1,\ldots,k$ we partition $[0,N)$ into intervals of length
$L=2^j$. Each interval supplies one request chosen uniformly from
its $L$ half-integer midpoints, in left-to-right interval order.
These $\sum_j N/2^j=N-1$ draws are independent and can all precede
play.

Conditional on the past at the start of a round and on the independent
random tape, the pool $A$ has $2N/L-1$ labels. If we hold $A$ fixed,
nearest-server distances can only decrease. Each midpoint has the
same weight $1/L$ in the sum of the conditional expectations over
the round, regardless of its interval. Thus we can use distances
to the nearest points of $A\cup\{0,N\}$ over the entire line segment
without adding any internal interval boundaries.

These points divide the segment into $2N/L$ pieces of integral lengths
$d_i$ summing to $N$. Pairing midpoints from the ends of a piece gives
a sum of distances to the nearer end of $d_i^2/4$ for even $d_i$ and
$(d_i^2+1)/4$ for odd $d_i$. Hence
\[
 \E[\text{round cost}\mid A,\text{past}]
 \ \ge\ \frac1{4L}\sum_i d_i^2
 \ \ge\ \frac{N^2}{4L(2N/L)}=\frac N8 .
\]
There is a gain in each of the two extreme rounds. In the first,
each of $N/2$ requests costs at least $1/2$. In the last, the mean
distance from a uniform midpoint to the sole remaining server is at
least $N/4$, attained at the median $N/2$. Since these rounds are
distinct, $\E\ALG\ge(k+2)N/8$.

\subsection{Spatially averaged imbalance}

The offline calculation separates the mean imbalance from the
fluctuations of the individual rounds. For $x\in[0,N)$ let $a(x)$
count unit-cell midpoints at or to the left of $x$, and let $s(x)$
count the retained servers there. The number of requests from the
rounds on that closed side minus $s(x)$ is denoted by $Z(x)$.
Each midpoint has total expected count $\sum_{j=1}^k2^{-j}=1-1/N$,
so $\E Z(x)=a(x)(1-1/N)-s(x)$. On the two half-cells of $[i,i+1)$
this mean is $-i/N$ and $1-(i+1)/N$, respectively. It follows that
\[
 \frac1N\int_0^N(\E Z(x))^2\,dx
      =\frac1{N^3}\sum_{i=0}^{N-1}i^2<\frac13 .
\]

In a round of length-$L$ intervals only the draw in the interval
containing a cut can contribute variance there. Its probability of
lying to the left takes values $i/L$ for $i=0,\ldots,L$. Each
interior value occupies length one and the endpoint values give
zero variance. Averaging over the cut within one interval therefore
gives the variance contribution of the round as
\[
      \frac1L\sum_{i=1}^{L-1}\frac iL(1-i/L)
          =\frac{1-L^{-2}}6 .
\]
Independence allows us to add these contributions over the $k$
rounds. Sorted transport on the retained servers and Cauchy--Schwarz
over the cut and the draws then yield
\[
   \E\OPT\le\int_0^N\E\abs{Z(x)}\,dx
       \le N\sqrt{\frac1N\int_0^N\E[Z(x)^2]\,dx}
       \le N\sqrt{(k+2)/6}.
\]
Comparing with $(k+2)N/8$ gives the lower bound $\sqrt{6(k+2)}/8$
for $\rho(\mathbf c)$ in Section~\ref{sec:explicit}. Indeed, any
smaller expected guarantee on every fixed input would persist under
averaging.

\subsection{The converse for martingale lifting}

When both servers and requests lie in $X$, a distributional lower
bound for matching passes to the spatial loss on $X$ with no change
of constant. Suppose a lift with constant $M'$ works for every
tree on $X$. The initial price $f_0(x)=x$ already forces
$M'\ge1$. Given any nonempty list of servers in $X$, we may put
an arbitrary law on request sequences in $X$ of the same length.
The program of Section~\ref{sec:dual} then gives a fractional online
policy of expected cost at most $M'\E\OPT$.

Here a single virtual pool suffices, so \eqref{eq:service} incurs
no replacement cost. A uniform shift on $[0,1)$ assigns the mark
to each deleted piece with probability equal to its length, even
for irrational endpoints. Thus the integral policy has no greater
expected cost. In particular we may use the very law for which the
fractional policy was chosen, without invoking minimax.

When $\mathcal H(X)>0$, the retained servers and rounded requests of
Section~\ref{sec:swap} all lie in $X$, so $M'\ge\sqrt{\mathcal H(X)}/34$.
For the full grid with $m\ge6$, let $k=\floor{\log_2(1+m/2)}$ and
$N=2^k$. The map $x\mapsto2x-1$ sends the equally spaced unpadded
instance into $\{0,\ldots,2N-2\}\subseteq\{0,\ldots,m\}$ and preserves
its ratio. The round estimate thus gives $M'\ge\sqrt{6(k+2)}/8$,
completing Theorem~\ref{lem:lift}.

\section{Computation and bit complexity}\label{sec:work}

The main cost of the policy in Section~\ref{sec:policy} is finding
a mixture of affine responses. It depends on the number of sites in
the group serving the current request. Even when all budgets change
at once, an optimal injection accounts for the earlier requests
without a single additional price search.

\subsection{One affine step}

All price tests for a request $r$ start from the same prefix. The
pool, signed mass and old support stay fixed throughout the search,
so we compute $\eta_r$, $e(r)$ and $\mu'$ only once. In the ellipsoid
search of Appendix~\ref{sec:cuts}, a center outside the price cube
requires only a box cut. At a center inside the cube the rounded
price determines both the threshold removal and the raised price.
We apply the drift only to a copy of a state that maximizes the
score at the raised price.

The copy contains the active list and slacks, gap endpoints and fixed
densities, and affine offset. As the price drifts back to the rounded
price, a scan of adjacent active pairs finds the next tight equality.
After a deletion the scan resumes with the affected rule updated.
Keeping the original time parameter throughout the drift lets us
compute each equality time directly from the initial lines. The
new offset follows by subtraction in \eqref{eq:freeze}.

A constant response suffices on the entire cube. Otherwise the
algorithm records each response with its affine gradient, and the
two reverse passes of Appendix~\ref{sec:cuts} recover the mixture
weights from the cuts. The list of cuts can be much longer than
the support needed at the next arrival. Once we have rounded the
average pool and charged the actual removal, only the compressed
mixture of at most $p+1$ states for $\mu'$ enters \eqref{eq:inv}.

\subsection{Arithmetic work}

We separate the preparation of a group from the work repeated at
each cut. With $\ell=\log_2(2n)$ and $p=d+1=\abs X\le a$, the
procedure of Appendix~\ref{sec:cuts} for Lemma~\ref{lem:cuts} takes
$T=O(p^2\ell)$ cuts when $p>1$. A singleton forces the removal
and requires no search.

A single scan of the integers through $m$ and the successive powers
of $33/32$ tabulates all integer length levels in $O(m+\ell)$ work.
In a new group, prefix sums of $\abs e\,\ell_{\rm sc}(\abs e)$
then give constant work per interval in $D(X)$, or $O(p^2)$ in all.
Integer division and comparisons of squares suffice for $j(X)$ and
$\ceil{\sqrt{1+j(X)}}$.

A query scores at most $p+1$ states with two-point rows. During
the ensuing drift there are at most $p-1$ deletions, each requiring
only linear scans to locate the first equality and compute the new
density and rows. Sorting keys and forming tail sums fit in the same
$O(p^2)$ operations per query. A matrix update or reverse projection
also takes $O(p^2)$ operations apart from rounding.

For $d\ge2$ the ideal center update in Appendix~\ref{sec:cuts}
requires just one reciprocal square root per cut. All coordinates
share the scalar $1/\sqrt{D_v}$, where $D_v=v^\top Hv$ for cut
normal $v$ and shape matrix $H$. To approximate it to the precision
required by the dyadic mesh $e$ of that appendix, we compare
$D_v4^j$ with one to find a starting value $y_0=2^j$
with $1/2<y_0\sqrt{D_v}\le1$. Doubling an exponent in the required
direction brackets $j$, and searching its binary digits with the
saved powers $4^{2^i}$ or their reciprocals costs
$O(\log(2+\abs j))$ operations by repeated squaring.

For the rational Newton iteration the relative error evolves by
\[
       y\longleftarrow y(3-D_vy^2)/2,\qquad
       \delta=1-y\sqrt{D_v},\qquad
       \delta_{\rm next}=\delta^2(3-\delta)/2 .
\]
As $0\le\delta<1/2$, the next value of $3\delta/2$ is at most the
square of its current value. We can test for sufficient accuracy
using only the rational inequality
\[
   2y_0(1-D_vy^2)\le e(d+1)/(2\max\{1,\|Hv\|_\infty\}).
\]
The left side bounds $1/\sqrt{D_v}-y$ because $1/\sqrt{D_v}<2y_0$.
Thus each center coordinate has error at most $e/2$ before rounding
to the nearest mesh point. Matrix entries are rounded by integer
division. The size estimates below give $O(\log(2+T+p\ell))$ scalar
operations for the shared approximation. In dimension one it suffices
to maintain the interval endpoints directly.

Finding a narrow direction by elimination at the end of the search
costs $O(d^3)$ operations. Repeating elimination for every column
of the mixture would cost too much. Instead we complete the independent
columns to a square basis with coordinate columns and maintain its
inverse. A nonzero coefficient of the incoming column on any
completion column gives a pivot there. Otherwise the new column
depends on the positive support, and we adjust the weights as in
Section~\ref{sec:oracle}. If the new column survives, an old weight
has vanished with nonzero dependence coefficient, providing a pivot.
Zero-weight columns can remain in the basis as completion columns.
Rescaling one pivot row and eliminating from the others takes
$O(p^2)$ work per insertion, so both reverse passes, compression
and pool averaging together cost $O(Tp^2)$.

Combining the cost per cut with the cut count gives
$O(p^2\ell(p^2+\log(2+T+p\ell)))$ operations per grid step.
The inequalities $\log(2+T+p\ell)=O(\ell)$ and
$p^2\ell\le(p^4+\ell^2)/2$ reduce this to $O((a^4+n^2)\ell)$.
Each affine budget performs just one such step, in the group
whose interval contains the new request. Starting a budget
requires one prefix optimization, indexing past requests and labels,
and accumulating the interpolation weights and injection cost.
Together these take $O(n^2+n\ell)$ operations. For real data a binary
search among $m+1$ thresholds locates each grid index by comparisons
with the left endpoint plus a rational multiple of $B$. The coordinate
spread never enters the iteration count.

For the binary policy only occupied paths are stored, with $O(n\ell)$
nodes per budget. Even a full scan for each of at most $n$ requests
during initialization and service costs $O(n^2\ell)$. There are at
most sixteen new budgets and sixteen services per arrival. Sorting,
grouping, the deterministic option, ordered couplings and selection
of the marked label fit within $O(n^2\ell)$ additional work. The
resulting worst-case bound includes preprocessing on the first arrival.

\subsection{Bit complexity}

Two features prevent rapid growth of denominators from one arrival to
the next. A fresh rule rounds the slope weights anew, and the mixture
weights used to average responses never enter subsequent interpolation
rules. We trace the bit lengths first within a state and then through
the search for a mixture.

Grid indices and $J,Q$ have $O(\ell)$ bits. Each unnormalized core
length times a rounded weight is a multiple of $1/(32J)$, so a row
uses $O(\ell)$ bits. Active slacks at call boundaries are multiples
of $1/Q$ because both drift prices are. Their increase per call is
at most $2m$, since $z\le m+\max f$ and $\max f-\min f\le m$.
Equality times use the original lines of the current drift, whose
coefficients have $O(\ell)$ bits after clearing $Q$. The offset changes
by $P_LF-P_{L'}f$. Even multiplying the increment denominators over
at most $n$ steps gives $O(n\ell)$ bits per offset coordinate and
$O(np\ell)$ bits for an intercept.

Each interpolation uses one gap, so the mass $\mu$ has a denominator
dividing the product of the $p-1$ successive site distances. This
adds $O(p\ell)$ bits even for an initial injection. A gradient uses
only this mass, integer lengths, the rounded pool and current rows.
Their common denominator is bounded by $Qm^{p-1}(32Jm)^p$,
independently of all old mixture weights. Thus a nonzero component
has magnitude at least $2^{-O(p\ell)}$.

The mesh and eigenvalue bounds in Appendix~\ref{sec:cuts} give
$O(T+\log(2d))$ bits for each recorded ellipsoid entry, since each
center displacement is bounded by the largest semiaxis plus rounding
error. For a nonzero cut it follows that $D_v\ge2^{-O(T+p\ell)}$,
while both $D_v$ and $\|Hv\|_\infty$ are at most $2^{O(T+p\ell)}$.
Hence $\abs j=O(T+p\ell)$ and an error $\delta\le2^{-C(T+p\ell)}$
for a sufficiently large absolute $C$ suffices for the stopping
test. Quadratic convergence gives $O(\log(2+T+p\ell))$ iterations.
At each iteration unreduced bit lengths grow by at most a constant
factor plus $O(T+p\ell)$ bits from $D_v$. They remain polynomial
and are discarded after rounding.

For the reverse passes, determinant bounds for rational elimination
give a starting direction of polynomial size. After the sign test
each reverse map is the identity or $I-v(Hv)^\top/D_v$. Its entries
and the multiplier functional have a common denominator of
$O(T+p\ell)$ bits. Including accumulated weights as extra coordinates
allows us to bound the product of at most $T$ such linear maps.
Denominator bit lengths add, while the product of the maximum
absolute row sums after clearing denominators bounds numerator growth.
Normalization divides by a positive total weight.

Likewise a compression basis consists of original columns and completion
columns. Clearing each column and applying determinant bounds gives
polynomial-size inverses and dependence coefficients. Once the
eliminating index is fixed, the reduction of weights is a rational
linear map of polynomial size, so the same product estimate applies
over at most $T$ insertions.

Finally, on rational inputs the prefix optima are sums of at most
$n$ input differences. Budgets are dyadic multiples with at most
sixteen replacements per arrival. Scaling and grid comparisons thus
preserve polynomial bit length in $n$ and the supplied input size.
Reducing intermediate fractions by the Euclidean algorithm gives the
claimed polynomial bit cost and completes the computational assertions
of Theorem~\ref{thm:main}.

\appendix

\section{Accuracy certificates from central cuts}\label{sec:cuts}

Lemma~\ref{lem:cuts} asks for a mixture of responses, while the usual
volume argument for central cuts produces a thin ellipsoid. To pass
from one to the other we follow a narrow direction backwards with
both signs. This specializes the accuracy certificate of Nemirovski,
Onn and Rothblum~\cite[\S4.3, Algorithm~4.2]{NOR}. We include the
details because only queries inside the cube produce feasible matching
decisions. We need a lower bound on their total weight as well as
rational directions and outward rounding.

\begin{proof}[Proof of Lemma~\ref{lem:cuts}]
In dimension zero a single query suffices. In positive dimension
we first construct the cuts, then recover the weights using only
enclosure at each step. This will let us round the ellipsoids without
altering the certificate.

\subsection{Forward cuts and a narrow direction}

The initial ellipsoid $E(c,H)=c+H^{1/2}\mathbb B_2^d$ with $c=0$
and $H=dI$ contains the cube. Its support function is
$s_E(u)=u^\top c+\sqrt{u^\top Hu}$. When $c$ is outside the cube,
a signed coordinate vector $v$ gives a box cut
$v^\top(x-c)\le0$ valid throughout the cube. When $c$ lies in the
cube, we make a \emph{productive} query and take $v$ to be the gradient
of the returned function. A zero gradient gives a constant answer
at least $B$ and ends the search. For a nonzero gradient, every
point where the answer falls below $B$ belongs to the half-space
$v^\top(x-c)\le0$. For both box and productive cuts the next
ellipsoid encloses the retained half of $E$, and no step requires
knowledge of $B$.

For $d\ge2$ and $D_v=v^\top Hv$, the ideal update is
\[
 c_* = c-\frac{Hv}{(d+1)\sqrt{D_v}},\qquad
 H_* = \frac{d^2}{d^2-1}
       \left(H-\frac{2(Hv)(Hv)^\top}{(d+1)D_v}\right).
\]
In ball coordinates with the first axis along the transformed normal,
the new center has first coordinate $-1/(d+1)$, with semiaxes
$d/(d+1)$ along that axis and $d/\sqrt{d^2-1}$ transversely.
For first coordinate $z\in[-1,0]$ and squared transverse norm at most
$1-z^2$, the normalized squared norm is at most
$1+2(d+1)z(z+1)/d^2\le1$, proving enclosure. By $\log(1+a)\le a$
the log volume ratio is at most
$-1/(d+1)+(d-1)/(2(d^2-1))=-1/(2(d+1))$.
For $d=1$ the retained half is itself an interval and we bisect
exactly.

The outward rounding below preserves enclosure while keeping the
volume ratio at most $\exp\bigl(-\tfrac{1}{4(d+1)}\bigr)$. Unless
we obtain a constant response, we perform
\[
 T=8d(d+1)\ceil{\log_2(2d/\rho)}\quad\text{cuts}.
\]
Relative to the unit ball, the initial volume is $d^{d/2}$, so
the final volume satisfies
\[
    \sqrt{\det H_T}
       \le d^{d/2}\exp\left(-\frac{T}{4(d+1)}\right)\le\rho^d .
\]
Since the positive diagonal pivots of $LDL^\top$ elimination on $H_T$
multiply to its determinant, some pivot is at most $\rho^2$.
Completing squares identifies it as the minimum quadratic form on
the corresponding coordinate vector plus a linear combination of
its predecessors. The minimizing vector has one coordinate equal to
one. Dividing it by its largest absolute coordinate therefore yields
$w$ with $\|w\|_\infty=1$ and $\sqrt{w^\top H_Tw}\le\rho$, rational
whenever the data are rational.

\subsection{Recovering the productive weights}

We follow $w$ and $-w$ backwards separately so that their terminal
center terms will cancel. Each pass must include the box cuts, since
they too may change the direction passed to an earlier cut.
At a cut with incoming ellipsoid $E(c,H)$ and output
direction $u$, the preceding direction is determined by
\[
 \beta=\max\left\{0,\frac{u^\top Hv}{v^\top Hv}\right\},\qquad
 u_-=u-\beta v .
\]
Writing $H=B_0B_0^\top$ identifies $\beta$ with the projection
multiplier of \cite[\S4.3]{NOR} for $B_0^\top u,B_0^\top v$. The
enclosure of the retained half-ellipsoid alone now implies
\begin{equation}\label{eq:support}
                s_E(u_-)+\beta v^\top c\le s_{\rm next}(u).
\end{equation}
When $\beta=0$ we have $u_-=u$ and a maximizer in the retained
half. For $\beta>0$, orthogonality $u_-^\top Hv=0$ puts a maximizing
displacement for $u_-$ on the cut plane, with the center available
if $u_-=0$. At that point the value in direction $u$ is
$s_E(u_-)+\beta v^\top c$, proving \eqref{eq:support}.

For $x$ in the cube, the initial direction satisfies
$u_0^\top x\le s_{E_0}(u_0)$. Telescoping \eqref{eq:support} gives
\[
 w^\top x\le s_{E_T}(w)+\sum_i\beta_i^+v_i^\top(x-c_i)
\]
and the analogous inequality for $-w$ with multipliers $\beta_i^-$.
Only after this traversal do we discard the nonpositive box terms.

At a common $x$ the two left sides cancel and the terminal supports
sum to at most $2\rho$. Thus the productive differences
$v_i^\top(x-c_i)$ with weights $\beta_i^++\beta_i^-$ sum to at
least $-2\rho$ throughout the cube.

To normalize these weights we still need a lower bound on their
sum $W_0$. Evaluating each sign at its own maximizing cube corner
makes the left sides add to $2\|w\|_1$, while the terminal supports
are unchanged. Each unweighted productive difference is at most
$2R$ there, whence
\[
             2\le2\|w\|_1\le 2\rho+2R W_0 .
\]
It follows that $W_0\ge(1-\rho)/R$. Since $V_i(c_i)\ge B$, normalizing
the productive weights gives a convex combination with loss at most
$2\rho/W_0\le4R\rho$ throughout the cube.

\subsection{Outward rounding}

It remains to justify the volume and enclosure bounds for the rational
updates. For $d\ge2$ we use $\kappa=1/(100d^2)$ and the largest dyadic
power $e\le\kappa4^{-T-2}/(10d)$. Any finer dyadic mesh would suffice
for containment, but the stated work and bit estimates use this
largest power. Alternatively, the current cut number can replace $T$ in this
choice, using the corresponding lower bound on the least eigenvalue.

We approximate each coordinate of $c_*$ within $e$ on this mesh.
For the shape matrix we round $(1+\kappa)^2H_*$ symmetrically within
$e$ per entry and add $deI$. The latter addition compensates for the
rounding perturbation, whose operator norm is at most $de$. Since
$H_*\succeq(d/(d+1))^2H$, induction gives a least ideal eigenvalue
of at least $4^{-T}$ through step $T$. The mesh choice therefore gives
\[
 (1+\kappa)^2H_*\preceq H_{\rm next}\preceq(1+\kappa)^3H_*,
 \qquad \|H_*^{-1/2}(c_{\rm next}-c_*)\|_2\le\kappa .
\]
The lower matrix bound and the center error give enclosure by the
triangle inequality. The upper bound limits the log volume inflation
to $3d\kappa/2\le1/(4(d+1))$, leaving the required contraction.
The largest eigenvalue grows by a factor of at most four per cut.
The reverse passes use the recorded rational matrices and centers,
so the support argument applies to the actual updates.
\end{proof}

\section*{Scope of verification}

The proofs of Theorems~\ref{thm:main} and~\ref{lem:lift}, including
the complexity analysis in Section~\ref{sec:work}, are analytic.
An earlier partial formalization concerned a
$\sqrt{\floor{\log_2(n+1)}}/18$ lower bound, a deterministic $2n-1$
prefix guarantee and an $O(\log^2 n)$ prefix guarantee with finitely
many fair bits. It also addressed a centerpoint proof of
Lemma~\ref{lem:cuts} and individual arithmetic estimates. Neither
theorem depends on that work.

The accompanying program \texttt{verify.py} uses exact rational
arithmetic on finite instances. For selected states in
Sections~\ref{sec:oracle} and~\ref{sec:affine} it checks the
interpolation and restart identities, the martingale identity and
the inequality over the entire price cube. The minimum of a tested
affine function on that cube is its intercept minus the sum of the
absolute slope coefficients. For \eqref{eq:Tb} the program tests
a finite model at $b=4,5,6,8$ and checks the corresponding weighted
sum. The argument for all $3\le b\le10$ and the integral estimate
are analytic.

One grid test starts from the identity on $X=\{0,1,3\}$ with supply
$(132,0,0)$. It deletes an active site at the 128th request and checks
the resulting fractional price scores on the next four arrivals.
This test includes two sites with zero supply, whereas the ordinary
real-coordinate algorithm uses only rounded supply sites. Other tests
cover restarts with requests between and outside the supply sites,
budget changes, label assignments, the selection thresholds and the
length count for binary mergers. For Section~\ref{sec:lower} the
program checks exchanged laws and lower-bound estimates on finite
instances. It also checks cut certificates from Appendix~\ref{sec:cuts}.
The reference code uses coordinatewise integer square roots for center
updates and tests the shared Newton approximation separately.

\section*{Author contributions and use of AI}

Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}